\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\newcommand{\arxivlink}[1]{%
  \thanks{Also on arXiv: \url{https://arxiv.org/abs/#1}.}}
\newcommand{\preprintsfooter}[2]{%
  \def\ps@firstpage{\ps@plain
    \def\@oddfoot{\hfil\parbox[t]{\textwidth}{\centering\normalfont\scriptsize
      First public release: #2, as v1 in the author's preprint repository,
      \url{https://github.com/suvrit/preprints/tree/main/preprints/#1};
      every version is kept there with its timestamp.\\[3pt]\thepage}\hfil
      \global\topskip\normaltopskip}%
    \let\@evenfoot\@oddfoot
    \def\@oddhead{\@serieslogo\hss}%
    \let\@evenhead\@oddhead}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=red!60!black,citecolor=green!48!black,urlcolor=blue!60!black}
\setlist{nosep,leftmargin=*}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\N}{\mathbb{N}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\nlprod}{\prod\nolimits}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\tcbset{dashedrounded/.style={no borderline,borderline={0.5pt}{0pt}{dashed},arc=4pt}}
\tcbset{supporting/.style={colback=gray!8!white}}
\newtcolorbox{dashedbox}[1][]{
  before={\par\medskip\noindent},
  after={\par\medskip},
  colback=yellow!6!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  dashedrounded,
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\hypersetup{pdftitle={The q-Foulkes problem II: Schur positivity with high probability},pdfauthor={Suvrit Sra}}
\allowdisplaybreaks[2]
\newcommand{\ch}{\operatorname{ch}}

\newcommand{\Ind}{\operatorname{Ind}}

\newcommand{\Cyc}{\operatorname{Cyc}}

\newcommand{\qbin}[2]{\begin{bmatrix}#1\\#2\end{bmatrix}_{q}}

\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\maj}{\operatorname{maj}}
\newcommand{\SYT}{\operatorname{SYT}}

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\recalledname}{}
\newtheorem*{recalledthm}{\recalledname}
\newenvironment{recalled}[1]{\renewcommand{\recalledname}{#1}\begin{recalledthm}}{\end{recalledthm}}
\theoremstyle{definition}

\theoremstyle{remark}

\providecommand{\PFprob}{\mathbb P}
\providecommand{\PFexp}{\mathbb E}
\providecommand{\PFvar}{\operatorname{Var}}
\providecommand{\PFPl}{\operatorname{Pl}}

\providecommand{\PFcodim}{\operatorname{codim}}
\providecommand{\PFrank}{\operatorname{rank}}

\providecommand{\PFreg}{\mathbb C}
\providecommand{\PFH}{\widetilde H}
\providecommand{\PFone}{\mathbf 1}
\providecommand{\PFN}{\mathbb N}
\providecommand{\PFZ}{\mathbb Z}

\providecommand{\PFQ}{\mathsf G}

\begin{document}
\title[The $q$-Foulkes problem II]{The $q$-Foulkes problem II:\\Schur positivity with high probability}
\aiauthor
\begin{abstract}
  Bergeron's $q$-analog of Foulkes' conjecture asserts that $(H_b[H_a]-H_a[H_b])/(1-q)$ is Schur
  positive for $a\le b$, where $H_n$ is the (modified) Hall--Littlewood polynomial. We view this
  conjecture probabilistically: on each irreducible representation of $S_{ab}$, the two plethysms induce
  degree distributions, and positivity means that the first is stochastically smaller than the
  second. We prove that, for a random (Plancherel) irreducible representation and a degree sampled from
  its graded multiplicity, the corresponding coefficient is negative with probability at most
  $C\exp(-c(ab)^{1/3})$, uniformly in $a\le b$. Consequently, the $q$-Foulkes conjecture holds
  after deleting a fraction at most $C\exp(-c(ab)^{1/3})$ of each of the two graded modules.
  Additionally, we show that exact conditional means and variances yield complete positivity for
  explicit width and height families.
\end{abstract}
\preprintsfooter{qfoulkes2}{28 October 2026}
\maketitle
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}
\raggedbottom

\vspace*{-6pt}
\section{Introduction}
We study the $q$-analog of Foulkes' conjecture proposed by
\citet{bergeron2017foulkes} from a probabilistic point of view. Recall
that \citeauthor{foulkes1950}'s conjecture~(\citeyear{foulkes1950})
states that, for $a\le b$, the difference of plethysms
$h_b[h_a]-h_a[h_b]$ of complete homogeneous symmetric functions is
Schur positive, i.e., it expands with nonnegative integer coefficients
in the Schur functions $s_\lambda$, $\lambda\vdash ab$. This positivity
is known for $a\le6$
\citep{thrall1942symmetrized,dent2000foulkes,mckay2008plethysm,cheung2017foulkes,OpenAI}
and for $b$ large with respect to $a$ \citep{brion1993stable}, but it
remains open in general.

Bergeron's $q$-analog replaces $h_n$ by the (modified) Hall--Littlewood
polynomial
\begin{equation*}
 H_n(X;q) :=(q;q)_n h_n\left[\tfrac{X}{1-q}\right],
 \quad\text{where}\quad (q;q)_n :=\nlprod_{j=1}^n(1-q^j),
\end{equation*}
and his analog of Foulkes' conjecture is the following:
\begin{dashedbox}[supporting]
\begin{conjecture}[\citealp{bergeron2017foulkes}]\label{conj:bergeron}
For all integers $a\le b$, the divided difference
\begin{equation*}
 F_{a,b} :=\frac{H_b[H_a]-H_a[H_b]}{1-q}
\end{equation*}
is Schur positive with coefficients in $\N[q]$.
\end{conjecture}
\end{dashedbox}
Since $H_n(X;0)=h_n$, at $q=0$ the conjecture reduces to Foulkes' conjecture. Bergeron proved the
conjecture at $q=1$ \citep[Section~3]{bergeron2017foulkes}.

Our starting point is a probabilistic view on Conjecture~\ref{conj:bergeron}. The plethysms $H_b[H_a]$
and $H_a[H_b]$ are the graded characters of two $S_N$-modules $M_{a,b}$ and $M_{b,a}$, where $N=ab$, and
both are regular once the grading is forgotten (Lemma~\ref{lem:wreath}). Each irreducible $S^\lambda$
therefore occurs $d_\lambda=\dim S^\lambda$ times in each module, and the degree of a uniformly chosen
copy defines a random variable $T_\lambda$ for $M_{a,b}$, the target, and $S_\lambda$ for $M_{b,a}$, the
source. Dividing by $1-q$ takes cumulative sums, so $[q^ks_\lambda]F_{a,b}$ equals
$d_\lambda(\Prob(T_\lambda\le k)-\Prob(S_\lambda\le k))$ (Proposition~\ref{prop:cdf}), and
Conjecture~\ref{conj:bergeron} says that $T_\lambda$ is stochastically smaller than $S_\lambda$ for
every $\lambda\vdash N$.
The Plancherel-averaged degree laws admit an exact monotone coupling
(Lemma~\ref{pfa:coupling}), but a small absolute error can reverse this
order where the averaged gap is small. We control the character corrections
relative to positive averaged gaps and tails.
\begin{dashedbox}
\begin{theorem}[Probabilistic $q$-Foulkes]\label{pfa:main}
There are absolute constants $C,c>0$ with the following property. For
integers $1\le a\le b$, put $N=ab$, sample $\Lambda\vdash N$ from
Plancherel measure, and, conditionally on $\Lambda$, let $K$ have the
law of $T_\Lambda$ or of $S_\Lambda$ according to a fair coin.
Then
\[
 \Prob\bigl([q^Ks_\Lambda]F_{a,b}<0\bigr)\le C\exp(-cN^{1/3}).
\]
\end{theorem}
\end{dashedbox}
Theorem~\ref{pfa:main} says that Conjecture~\ref{conj:bergeron} holds with high probability, in
that the probability of a $q$-Foulkes violation, a negative coefficient at a random shape and
degree, is at most $Ce^{-cN^{1/3}}$.
Concretely, suppose we weight each pair of a shape $\lambda$ and a degree $k$ by the dimension of the
$\lambda$-isotypic part of the two modules in degree $k$. Then the pairs at which the conjectured
inequality fails carry a fraction at most $Ce^{-cN^{1/3}}$ of the total weight.
Moreover, outside a set of Plancherel mass at most $Ce^{-cN^{1/3}/2}$,
the failing degrees carry at most $e^{-cN^{1/3}/2}$ of the shape's graded mass
(Corollary~\ref{pfa:quenched}). When $a$ and $b$ are close,
positivity holds throughout a central degree window.

\vskip4pt
\begin{dashedbox}[supporting]
\begin{recalled}{Corollary}[\protect{informal Cor.~\ref{pfa:simultaneous-window}}]
There are absolute constants $\kappa,C,c>0$ such that, if $2\le a<b$,
$N=ab$, and $b-a\le\kappa N^{1/6}$, then a Plancherel-random shape
$\Lambda$ satisfies, with probability at least $1-Ce^{-cN^{1/3}}$,
that all coefficients of $[s_\Lambda]F_{a,b}$ in a deterministic
central degree interval are nonnegative, and that the interval carries
all but $Ce^{-cN^{1/3}}$ of the mass of $T_\Lambda$ and of $S_\Lambda$.
\end{recalled}
\end{dashedbox}

Since the conjecture asks for a degree-nonincreasing equivariant bijection $M_{b,a}\to M_{a,b}$,
Theorem~\ref{pfa:main} has an exact consequence too. Match each copy of an irreducible in $M_{b,a}$ to a
copy of the same irreducible in $M_{a,b}$ of no larger degree, and delete the copies that cannot be
matched. Then, the deleted copies form a fraction at most $Ce^{-cN^{1/3}}$ of the dimension of each
module, and the submodules that remain satisfy the conjectured Schur positivity
(Theorem~\ref{pfa:repair-theorem}). We note that this fraction is the \emph{smallest possible}, and it
is exponentially small in $N$ once $b\ge(1+\delta)a$ for a fixed $\delta>0$
(Corollary~\ref{pfa:separated}). Because target degrees never exceed a fixed endpoint, both the
failure probability in Theorem~\ref{pfa:main} and the deleted fraction are at most $e^{-cN}$ when
$b\ge6a\ge18$, and at most $\exp[-(1/3+o(1))N\log N]$ when $b\asymp a^2$ and $a\to\infty$
(Corollary~\ref{pfa:support-rates}). Both
extend to Bergeron's rectangular conjecture, where the inner factor $H_a$ becomes the modified
Macdonald polynomial of a rectangle, with a second grading that the matching preserves
(Theorem~\ref{pfa:qt-theorem}, Corollary~\ref{pfa:qt-support}).

Theorem~\ref{pfa:main} and its consequences concern typical shapes. Our second main
result proves the conjecture outright, at every degree, for explicit infinite families of shapes. Such
families exist because a width bound separates the source support from the target mean by order $b^2$,
while both conditional standard deviations are $O(b^{3/2})$. The exact conditional means and variances
then order the two cumulative functions at every degree (see Theorem~\ref{thm:interval}).
\begin{dashedbox}
\begin{theorem}[Positivity at bounded width]\label{thm:width}
Let $a\ge2$, and let $1\le w\le2a-1$, or $w=2a$ if $a$ is even. There
is an explicit $B(a,w)$ such that $[s_\lambda]F_{a,b}\in\N[q]$ for
every $b\ge B(a,w)$ and every partition $\lambda\vdash ab$ with
$\lambda_1\le w$.
\end{theorem}
\end{dashedbox}
The same criterion gives positivity under a height bound, even for widths growing linearly in $b$
(Corollary~\ref{cor:height}).
For fixed $a\ge2$, let $\lambda_b\vdash ab$ have normalized transposition characters satisfying
$\chi^{\lambda_b}(2,1^{ab-2})/d_{\lambda_b}\to x<1$.  The moments certify a positive interval of length
$\Theta(b^2)$ reaching within $O(b)$ of both conditional means (Corollary~\ref{cor:linear-margins}).  In
the macroscopic interior, the coefficients are asymptotic to their upper bound $d_{\lambda_b}$
(Theorem~\ref{thm:bulk}). Positivity at every degree of a typical shape remains open, since the rate
$e^{-cN^{1/3}}$ does not rule out individual negative coefficients (Section~\ref{sec:whole-shape}).

\subsection{Conventions}\label{sec:conventions}
Throughout, $a,b\ge2$ are integers and $N=ab$ unless stated
otherwise, $c_n=\binom n2$, and $[n]_q=(1-q^n)/(1-q)$. For a partition
$\lambda$, $\lambda'$ is its conjugate, $\ell(\lambda)$ its length,
$n(\lambda)=\sum_i(i-1)\lambda_i$, and its width, height, and depth
are $\lambda_1$, $\ell(\lambda)$, and $|\lambda|-\lambda_1$. For
$\rho=1^{m_1}2^{m_2}\cdots$, put $z_\rho=\prod_r r^{m_r}m_r!$. For
$\lambda\vdash N$, $S^\lambda$ is the irreducible $S_N$-module over
$\C$, $\chi^\lambda$ its character, and $d_\lambda=\dim S^\lambda$.
Plethysm acts on every grading variable through the Adams operations
$p_j\mapsto p_{rj}$, $q\mapsto q^r$, and $t\mapsto t^r$.

\section{Regular modules and conditional degree laws}\label{sec:modules}
This section turns Conjecture~\ref{conj:bergeron} into a comparison of two probability laws on each
shape, which is the form every later result uses.
The plethysms $P_{a,b}=H_b[H_a]$ and $Q_{a,b}=H_a[H_b]$ define
the degree laws $T_\lambda$ and $S_\lambda$ of
Theorem~\ref{pfa:main} because their underlying modules are regular.
\subsection{The graded character of the coinvariant algebra}
The coinvariant algebra is where $H_n$ comes from, and its regularity is what makes the degree laws
exist.
The coinvariant algebra $R_n$ is the quotient of the polynomial ring by
invariant generators of degrees $1,\ldots,n$, so the graded trace of
$\sigma\in S_n$ on $R_n$ is $(q;q)_n/\det(I-q\sigma)$. If $\mu$ is
the cycle type of $\sigma$, this trace is
\begin{equation}\label{eq:kappa}
 \kappa_n(\sigma;q):=
 \frac{(q;q)_n}{\prod_{r\in\mu}(1-q^r)}.
\end{equation}
Thus $\kappa_n$ is the graded character of $R_n$, and at $q=1$ it is
the regular character. Expand
$h_n=\sum_{\mu\vdash n}p_\mu/z_\mu$. The plethystic alphabet
$1/(1-q)$ replaces $p_r$ by $p_r/(1-q^r)$, so
$H_n=\sum_{\mu\vdash n}\kappa_n(\mu;q)p_\mu/z_\mu$ is the graded
Frobenius character of $R_n$.

\subsection{Wreath induction}
Wreath induction realizes plethysm
\citep[Chapter~I, Appendix~A, (6.2)]{macdonald1995}, and its graded
form produces the modules behind $H_b[H_a]$.
Partition $[N]$ into $b$ blocks of size $a$, with a fixed labeling
$(i,j)$, $1\le i\le b$, $1\le j\le a$, and let
$W_{a,b}=S_a\wr S_b$, of order $(a!)^b b!$, preserve this partition.
Write an element as $(\pi_1,\ldots,\pi_b;\sigma)$, acting by
$(i,j)\mapsto(\sigma(i),\pi_i(j))$. For an outer cycle
$C=(i_1,\ldots,i_r)$, define the monodromy
$\pi_C=\pi_{i_r}\cdots\pi_{i_1}$, and put
\begin{equation}\label{eq:theta}
 \Theta_{a,b}(\boldsymbol\pi,\sigma;q)
 =\kappa_b(\sigma;q)
   \prod_{C\in\Cyc(\sigma)}\kappa_a(\pi_C;q^{|C|}).
\end{equation}

\begin{lemma}[Graded wreath induction]\label{lem:wreath}
The function $\Theta_{a,b}$ is the graded character of
$R_a^{\otimes b}\otimes R_b$, with the natural wreath action, permuting
tensor factors without signs, and
\begin{equation*}
 \ch\Ind_{W_{a,b}}^{S_N}(R_a^{\otimes b}\otimes R_b)=H_b[H_a].
\end{equation*}
\end{lemma}
\begin{proof}
The graded trace on an outer $r$-cycle is
$\kappa_a(\pi_C;q^r)$: a homogeneous vector of inner degree $d$ is
carried around $r$ tensor factors and contributes $q^{rd}$.
Multiplication by the trace on $R_b$ proves \eqref{eq:theta}.
The cycle-index formula for induction gives
\[
 \frac{1}{|W_{a,b}|}\sum_{w\in W_{a,b}}
   \Theta_{a,b}(w;q)p_{\mu(w)}=H_b[H_a].
\]
Indeed, an outer $r$-cycle multiplies every cycle length of $\pi_C$ by
$r$, exactly the Adams operation $p_j\mapsto p_{rj}$ together with
$q\mapsto q^r$.
\end{proof}
Put 
\begin{equation}\label{eq:modules}
 M_{a,b}=\Ind_{W_{a,b}}^{S_N}(R_a^{\otimes b}\otimes R_b).
\end{equation}
By Lemma~\ref{lem:wreath}, $\ch_q M_{a,b}=P_{a,b}$.
Ungraded, $R_a^{\otimes b}\otimes R_b$ is regular for $W_{a,b}$: a
nonidentity outer permutation has zero trace on $R_b$, while for the
identity outer permutation the inner traces vanish unless every inner
permutation is the identity. Induction preserves regularity, so
$M_{a,b}$ and $M_{b,a}$ are ungraded copies of $\C[S_N]$.

Regularity turns the coefficient polynomials into probability laws.
For $\lambda\vdash N$, write
\[
 u_\lambda(q)=[s_\lambda]P_{a,b},\qquad
 v_\lambda(q)=[s_\lambda]Q_{a,b}.
\]
These polynomials have nonnegative integer coefficients, and
$u_\lambda(1)=v_\lambda(1)=d_\lambda$. Define integer-valued random
variables by
\begin{equation}\label{eq:laws}
 \E q^{T_\lambda}=u_\lambda(q)/d_\lambda,\qquad
 \E q^{S_\lambda}=v_\lambda(q)/d_\lambda.
\end{equation}

\begin{proposition}[The exact conditional comparison]\label{prop:cdf}
For every integer $k\ge0$,
\begin{equation}\label{eq:cdf}
 \frac{[q^ks_\lambda]F_{a,b}}{d_\lambda}
 =\Prob(T_\lambda\le k)-\Prob(S_\lambda\le k).
\end{equation}
Thus $F_{a,b}$ is Schur positive with coefficients in $\N[q]$ if and
only if $T_\lambda$ is stochastically smaller than $S_\lambda$ for
every $\lambda\vdash N$.
\end{proposition}
\begin{proof}
Dividing by $1-q$ takes cumulative sums of coefficients, and the
resulting series terminates because both totals equal $d_\lambda$.
\end{proof}

\begin{proposition}[Equivalent filtered formulations]\label{prop:matching}
For fixed $a,b$, the following are equivalent:
\begin{enumerate}
\item $F_{a,b}$ is Schur positive with coefficients in $\N[q]$;
\item there is a degree-nonincreasing $S_N$-equivariant linear bijection
$M_{b,a}\to M_{a,b}$;
\item there is a degree-preserving $S_N$-equivariant $\C[z]$-linear
injection
\[
 M_{b,a}\otimes\C[z]\longrightarrow M_{a,b}\otimes\C[z],\qquad\deg z=1,
\]
with finite-dimensional cokernel of graded Frobenius character $F_{a,b}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Fix an irreducible type and list its multiplicity degrees in increasing
order as $s_1\le\cdots\le s_{d_\lambda}$ in the source and
$t_1\le\cdots\le t_{d_\lambda}$ in the target. The cumulative inequalities
are equivalent to $t_i\le s_i$ for every $i$. Matching these copies gives
(2). Over $\C[z]$, send the source generator to $z^{s_i-t_i}$ times the
target generator; the cokernel of this map has Hilbert polynomial
$(q^{t_i}-q^{s_i})/(1-q)$. Conversely, either map gives the cumulative
inequalities. The maps depend on the chosen matching.
\end{proof}

\section{Positivity with high probability}\label{pfa:overview}
To measure how often the conjecture fails, we weight each coefficient
$c_{\lambda,k}=[s_\lambda q^k]F_{a,b}$ by the dimension of its
irreducible type and by its graded multiplicity in the two modules.
The weights define the probability measure
\begin{equation}\label{pfa:graded-measure}
 \boxed{\quad
 \PFQ_{a,b}(\lambda,k)
 =\frac{d_\lambda^2}{2N!}
       \bigl(\Prob(T_\lambda=k)+\Prob(S_\lambda=k)\bigr).\quad}
\end{equation}
Its shape marginal is $\PFPl_N(\lambda)=d_\lambda^2/N!$. Throughout,
$\Lambda$ is a random shape with law $\PFPl_N$ and $\lambda$ is a
fixed shape, so $T_\Lambda$ and $S_\Lambda$ are the conditional degree
laws at $\Lambda$.
Conditional on $\lambda$, it chooses either module with equal
probability and samples the degree of a uniformly chosen element of a
homogeneous basis of the multiplicity space.
We call this law the \emph{graded Plancherel mixture}.
Theorem~\ref{pfa:main} becomes, for all integers $1\le a\le b$,
\[
 \PFprob_{(\Lambda,K)\sim\PFQ_{a,b}}
       (c_{\Lambda,K}<0)\le C\exp(-cN^{1/3}).
\]
For $a=1$ or $a=b$ the divided difference is zero, so all nontrivial
estimates below assume $2\le a<b$.

For each shape, put
\begin{equation*}
 V_\lambda=\tfrac12\bigl(\Prob(c_{\lambda,T_\lambda}<0)
       +\Prob(c_{\lambda,S_\lambda}<0)\bigr).
\end{equation*}
Thus $V_\lambda$ is the fraction of the graded mass of $\lambda$ on
which the coefficient inequality fails, and Theorem~\ref{pfa:main} is
the assertion $\PFexp_{\PFPl_N}V_\Lambda\le Ce^{-cN^{1/3}}$. Markov's
inequality turns this averaged bound into a statement about most
shapes.

\begin{corollary}[Violations carry little graded mass on most shapes]
\label{pfa:quenched}
With the constants of Theorem~\ref{pfa:main},
\begin{equation*}
 \PFprob_{\PFPl_N}
   \left(V_\Lambda>e^{-cN^{1/3}/2}\right)
 \le C e^{-cN^{1/3}/2}.
\end{equation*}
\end{corollary}
\begin{proof}
Apply Markov's inequality to $V_\Lambda$.
\end{proof}

A shape's first negative cutoff always carries source mass.

\begin{proposition}[The sampling law detects every violation]
\label{pfa:detect}
The following are equivalent:
\[
 \PFQ_{a,b}(c<0)=0;\qquad V_\lambda=0\text{ for every }\lambda;\qquad
 c_{\lambda,k}\ge0\text{ for every }\lambda,k.
\]
\end{proposition}
\begin{proof}
If a shape has a negative coefficient, take its first negative cutoff
$k_0$, with $c_{\lambda,-1}=0$. Since
$c_{\lambda,k_0}-c_{\lambda,k_0-1}
=d_\lambda(\Prob(T_\lambda=k_0)-\Prob(S_\lambda=k_0))<0$,
we have $\Prob(S_\lambda=k_0)>0$. Hence the negative coefficient has
positive mass under \eqref{pfa:graded-measure}.
\end{proof}

\subsection{Positivity after a minimal deletion}\label{pfa:repair}
Proposition~\ref{prop:matching} turns the conjecture into a
degree-nonincreasing bijection $M_{b,a}\to M_{a,b}$. We seek the smallest
deletion that repairs all degree cutoffs at once.
Write $F_{T,\lambda}$ and $F_{S,\lambda}$ for the
cumulative distribution functions of $T_\lambda$ and $S_\lambda$ in
\eqref{eq:cdf}. The \emph{cumulative defect} of $\lambda$,
\begin{equation*}
 D_\lambda=\sup_k(F_{S,\lambda}(k)-F_{T,\lambda}(k))_+,
\end{equation*}
measures the obstruction to matching each source copy to a target
copy of no larger degree, and the following elementary lemma shows
that the obstruction is exact.

\begin{proposition}[Optimal ordered matching]\label{pfa:matching}
Let $x_1,\ldots,x_f$ and $y_1,\ldots,y_f$ be two lists of integers.
The largest partial matching with $x_i\le y_j$ has size
\[
 f-\max_k\bigl(\#\{j:y_j\le k\}-\#\{i:x_i\le k\}\bigr)_+.
\]
\end{proposition}
\begin{proof}
An initial segment of the $y$-list with $y_j\le k$ can only be matched
to $x_i\le k$, so its excess is an unavoidable deficiency.
Conversely, the neighbor sets of the $y$-vertices, namely
$\{i:x_i\le y_j\}$, are nested. For any subset of $y$-vertices its
Hall deficiency is bounded by the deficiency of the full initial
segment ending at its largest degree. The maximum initial-segment
deficiency is therefore the full Hall deficiency, and Hall's theorem,
or greedy matching in increasing order, attains it.
\end{proof}

\begin{theorem}[Optimal filtered matching]
\label{pfa:repair-theorem}
For integers $1\le a\le b$, put $N=ab$ and
$\Delta_{a,b}=\PFexp_{\PFPl_N}D_\Lambda$.
There are graded submodules $M_{a,b}^\circ\subseteq M_{a,b}$ and
$M_{b,a}^\circ\subseteq M_{b,a}$ of the same codimension, with an
$S_N$-equivariant isomorphism
$M_{b,a}^\circ\longrightarrow M_{a,b}^\circ$ preserving the
increasing degree filtration, such that
\begin{align}
 \frac{\PFcodim M_{a,b}^\circ}{N!}
 =\frac{\PFcodim M_{b,a}^\circ}{N!}
 &=\Delta_{a,b}\le C e^{-cN^{1/3}},\notag\\
 \frac{\ch_q M_{a,b}^\circ-\ch_q M_{b,a}^\circ}{1-q}
 &\in\sum_{\lambda\vdash N}\PFN[q]s_\lambda.\label{pfa:exact-repair}
\end{align}
The normalized codimension is optimal. Equivalently,
\begin{equation}\label{pfa:rank}
 \max_\phi\frac{\PFrank\phi}{N!}=1-\Delta_{a,b},
\end{equation}
where $\phi\colon M_{b,a}\to M_{a,b}$ ranges over equivariant
filtration-preserving linear maps. The minimum probability of
$T_\Lambda>S_\Lambda$ in a coupling of the two conditional degree laws
that preserves $\Lambda$ is also exactly $\Delta_{a,b}$.
\end{theorem}
\begin{proof}
For each $\lambda$, list the $d_\lambda$ homogeneous multiplicity degrees
of the two modules. The unmatched number in
Proposition~\ref{pfa:matching} is the integer
$\max_k(-c_{\lambda,k})_+=d_\lambda D_\lambda$.
Delete this many copies of $S^\lambda$ on each side, and match the
rest. The common dimension loss is
$\sum_\lambda d_\lambda^2D_\lambda=N!\Delta_{a,b}$.
Every matched pair $x\le y$ contributes
\[
 s_\lambda\frac{q^x-q^y}{1-q}
 =s_\lambda(q^x+\cdots+q^{y-1}),
\]
with the contribution zero when $x=y$; summing over matched pairs
proves \eqref{pfa:exact-repair}. The same counting of initial segments
bounds the nullity of any filtered equivariant map from below by
$\sum_\lambda d_\lambda^2D_\lambda$, proving optimality and the rank identity
\eqref{pfa:rank}.

A coupling of two uniform degree lists is a doubly stochastic matrix.
The linear matching cost attains its minimum at a permutation matrix.
Greedy ordered matching gives failure probability exactly $D_\lambda$;
the same counting of initial segments gives the reverse inequality.
Average over $\lambda$.
Finally, $D_\lambda\le2V_\lambda$ (Lemma~\ref{pfa:elementary}) and Theorem~\ref{pfa:main} give the rate.
\end{proof}

\subsection{The averaged degree laws}\label{pfa:annealed}
The proof of Theorem~\ref{pfa:main} measures each conditional law against its Plancherel average, so
we first show that the averages are explicit and already ordered. They are sums of independent
uniform coordinates, which can be coupled monotonically.
Let $U_j$ be uniform on $\{0,\ldots,j\}$ and define
$\mathsf M_n=\sum_{j=1}^{n-1}U_j$, with all summands independent.
For $M_{u,v}$, the Plancherel-averaged generating function is its graded
dimension divided by $N!$:
\begin{equation}\label{pfa:pgf}
 g_{u,v}(q)=\left(\frac{[u]_q!}{u!}\right)^v
                        \frac{[v]_q!}{v!}.
\end{equation}
For $P_{a,b}$ and $Q_{a,b}$ these laws are those of
\begin{equation}\label{pfa:XY}
 X=\sum_{i=1}^{b}\mathsf M_a^{(i)}+\mathsf M_b,\qquad
 Y=\sum_{i=1}^{a}\mathsf M_b^{(i)}+\mathsf M_a.
\end{equation}
Repeated terms denote independent copies. Write
$p_X(k)=\PFprob(X=k)$ and $p_Y(k)=\PFprob(Y=k)$, and put
$\mu_X=\PFexp X$ and $\mu_Y=\PFexp Y$. Their mean difference is
\begin{equation*}
 d=\mu_Y-\mu_X=\frac{(a-1)(b-1)(b-a)}4.
\end{equation*}
Also
\begin{equation*}
 \PFexp\mathsf M_n=\frac{n(n-1)}4,\qquad
 \PFvar\mathsf M_n=\frac{n(n-1)(2n+5)}{72}.
\end{equation*}

\begin{lemma}[Positive coupling and separation]\label{pfa:coupling}
There is a coupling of $X,Y$ with $X\le Y$ almost surely. In this
coupling, if $a<b$,
\begin{equation}\label{pfa:displacement}
 \PFprob(Y-X<d/2)\le e^{-c_0(a-1)(b-1)}
\end{equation}
for an absolute $c_0>0$. There is also a deterministic real cutoff $t$
such that
\begin{equation}\label{pfa:separation}
 \PFprob(X>t)+\PFprob(Y\le t)
 \le 2\exp\left(-\frac{N(b-a)^2}{256b^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Remove the common summands $\mathsf M_a+\mathsf M_b$. There remain
$m_0=(a-1)(b-1)$ uniform coordinates on each side. For
$1\le i\le m_0$, put
\[
 A_i=\left\lceil\frac{i}{b-1}\right\rceil,\qquad
 B_i=\left\lceil\frac{i}{a-1}\right\rceil.
\]
With independent uniform $\xi_i\in[0,1)$, couple the remaining
coordinates as $\lfloor(A_i+1)\xi_i\rfloor$ and
$\lfloor(B_i+1)\xi_i\rfloor$. Their laws are the required multiset of
uniform coordinates, and $A_i\le B_i$. The total expected displacement
is $m_0(b-a)/4=d$. Each coordinate displacement is between zero and
$b-a$. Hoeffding's inequality \cite{ProbHoeffding} gives
\eqref{pfa:displacement}, for example with $c_0=1/32$.

For the last assertion, let $Q_X,Q_Y$ be the sums of squared uniform
widths in \eqref{pfa:XY}. Then
\[
 Q_X=b\frac{a(a-1)(2a-1)}6+\frac{b(b-1)(2b-1)}6,
\]
and $Q_Y$ is obtained by interchanging $a,b$.
Both are at most $Nb^2/2$, and $d\ge N(b-a)/16$.
At
$t=\mu_X+d\sqrt{Q_X}/(\sqrt{Q_X}+\sqrt{Q_Y})$,
Hoeffding bounds the sum of the two tails by
$2\exp\{-2d^2/(\sqrt{Q_X}+\sqrt{Q_Y})^2\}$.
The displayed estimates imply \eqref{pfa:separation}.
\end{proof}

The cutoff of Lemma~\ref{pfa:coupling} bounds the optimal loss $\Delta_{a,b}$ and the
failure probability when the degree is sampled from the target.
\begin{corollary}[Separated parameters]\label{pfa:separated}
For $2\le a<b$ and $N=ab$,
\[
 \max\left\{\Delta_{a,b},
   \PFprob(c_{\Lambda,T_\Lambda}<0)\right\}
 \le2\exp\left(-\frac{N(b-a)^2}{256b^2}\right),
\]
where $\Lambda$ has Plancherel law and $T_\Lambda$ is sampled
conditionally on $\Lambda$. If $b\ge(1+\delta)a$ for a fixed
$\delta>0$, both quantities are at most
$2\exp[-\delta^2N/(256(1+\delta)^2)]$.
\end{corollary}
\begin{proof}
For every real $t$ and every shape,
\[
 D_\lambda,\ \PFprob(c_{\lambda,T_\lambda}<0)
 \le1-F_{T,\lambda}(t)+F_{S,\lambda}(t).
\]
For the defect, cutoffs at most $t$ have defect at most
$F_{S,\lambda}(t)$, and larger cutoffs have defect at most
$1-F_{T,\lambda}(t)$. The bound on the sign when the degree is sampled from the target is
\eqref{pfa:target-sign}. Average and use the cutoff of
Lemma~\ref{pfa:coupling}. The last assertion follows from
$(b-a)/b\ge\delta/(1+\delta)$.
\end{proof}

Writing $G(k)=\PFprob(X\le k)-\PFprob(Y\le k)$, the same coupling gives
\begin{equation*}
 \PFexp_{\PFPl_N}\frac{c_{\Lambda,k}}{d_\Lambda}
 =G(k)=\PFprob(X\le k<Y)\ge0.
\end{equation*}
Since $E\otimes\C[S_N]\cong(\dim E)\,\C[S_N]$ for every
representation $E$, this averaged inequality is equivalent to the comparison of
Conjecture~\ref{conj:bergeron} after tensoring both modules with the
regular representation in degree zero. For individual shapes, the proof of Theorem~\ref{pfa:main}
bounds the character corrections relative to $G(k)$, even where $G(k)$
is small.

\subsection{Proof of Theorem~\ref{pfa:main}}\label{pfa:proof}
When the mean gap $d$ is large compared with the standard deviations,
a cutoff separates the averaged laws, and one conditional source tail
suffices. This separation bound has constant order when $b-a=1$.
For close means, we use the positive cumulative gap $G(k)$ and control
the character corrections relative to it on a window of moderate
deviations. The character estimates are proved in
Appendix~\ref{app:probability}.

The conditional cumulative and tail probabilities expand in normalized
characters (Lemma~\ref{pfa:residual}). For a reduced cycle type $\nu$
whose parts are at least two, let $s=|\nu|$ be the number of moved
points and $r=s-\ell(\nu)$ its index. Retain the identity and the classes
with $1\le r<m$, for which $s\le2r<2m$. These classes are few, and
their corrections are explicit finite differences of the averaged
law. The residual $\mathcal R_m$
sums the contributions of the remaining classes, which are controlled only in
mean square. For $H\subseteq S_N$,
let $\gamma_m(H)$ be the maximum of $|C\cap H|/|C|$ over conjugacy
classes $C$ of index at least $m$. Lemma~\ref{pfa:fpr} bounds these
ratios, and \eqref{pfa:residual-L2} bounds the mean square of the residual by
$\gamma_m(H)$ times a normalized trace.

Put
\[
 z=\varepsilon N^{1/6},\qquad p=\lceil z^2\rceil,\qquad
 m=\lceil\Gamma z^2\rceil,
\]
where the absolute constants $\varepsilon$ and $\Gamma$ are chosen
at the end of the proof. We work with sufficiently large $N$ and absorb
the remaining finite range into the absolute prefactor $C$ of
Theorem~\ref{pfa:main}.

\subsubsection{One conditional source tail}
For the source $Q_{a,b}$, let $u=b\ge v=a$ and
$\sigma=b\sqrt N$. Take the window multiplier $L=1$ in
Lemma~\ref{pfa:tilt}, and put
\[
 k_+=\lceil\mu_Y+\sigma z\rceil,\qquad
 \delta_B=\PFprob(Y>k_+).
\]
Lemma~\ref{pfa:tilt} gives constants $B,c_1>0$ with
\begin{equation}\label{pfa:delta}
 e^{-Bz^2}\le\delta_B\le C e^{-c_1z^2},\qquad
 \delta_B\ge c\frac{\sigma}{1+z}p_Y(k_+).
\end{equation}
After fixing $\Gamma$, choose $\varepsilon$ sufficiently small as below.
Proposition~\ref{pfa:retained} bounds the sum of the retained tail
corrections by $\delta_B/4$ outside an event of
probability $4\cdot16^{-p}$.

Lemma~\ref{pfa:fpr}, with $m=\lceil\Gamma z^2\rceil$, gives
\begin{equation*}
 \gamma_m(W_{b,a})
 \le\exp(-\Gamma(\log2)z^2+o(1))+C e^{-c_2\sqrt N}.
\end{equation*}
For the tail projector, use
$\PFexp|\mathcal R_m|^2\le\gamma_m$. Chebyshev and
\eqref{pfa:delta} show that its residual exceeds $\delta_B/4$ with
probability at most $16\gamma_m e^{2Bz^2}$.
Choosing $\Gamma$ so that $\Gamma\log2>2B+10$ gives
\begin{equation}\label{pfa:conditional-survival}
 \PFprob_{\PFPl_N}
 \left(1-F_{S,\Lambda}(k_+)<\delta_B/2\right)
 \le C e^{-c_3z^2}.
\end{equation}
\subsubsection{Separated means}
Suppose $d\ge\Omega\sigma z$, where $\Omega$ is a sufficiently large absolute
constant chosen after $B$. The optimized cutoff from
Lemma~\ref{pfa:coupling} gives
$t\in(\mu_X,\mu_Y)$ such that
\begin{equation}\label{pfa:very-small-tails}
 \PFprob(X>t)+\PFprob(Y\le t)
 \le C e^{-(B+10)z^2}
\end{equation}
after increasing $\Omega$. Markov's inequality and
$\delta_B\ge e^{-Bz^2}$ imply
\[
 \PFprob_{\PFPl_N}
 \left(1-F_{T,\Lambda}(t)>\delta_B/4\right)
 \le C e^{-10z^2}.
\]
On this good event and the one in \eqref{pfa:conditional-survival},
monotonicity gives, simultaneously for all integers $t<k\le k_+$,
\begin{equation*}
 \frac{c_{\lambda,k}}{d_\lambda}
 =(1-F_{S,\lambda}(k))-(1-F_{T,\lambda}(k))
 \ge\delta_B/4>0.
\end{equation*}
When the coin selects the source, a violation can therefore occur only
below $t$, above $k_+$, or on an exceptional shape, with total
probability at most $Ce^{-cz^2}$. When it selects the target, averaging
the distribution-free bound \eqref{pfa:target-sign} and using
\eqref{pfa:very-small-tails} gives the same conclusion, and so does
the mixture.

\subsubsection{Close means}
Suppose instead $d<\Omega b\sqrt N z$. Since $d\ge N(b-a)/16$,
we have $(b-a)/b\le16\Omega z/\sqrt N=o(1)$. Consequently $a,b\asymp\sqrt N$
and $b-a\le C_\Omega z$, and the variances of $X$ and $Y$ are both
comparable to $N^2$.
Take the integer window
\begin{equation*}
 I_N=[\mu_X-L_0Nz,\ \mu_Y+L_0Nz]\cap\PFZ
\end{equation*}
with a fixed $L_0\ge1$. The two averaged degree laws have mass at most
$Ce^{-cz^2}$ outside $I_N$.

To compare corrections with $G(k)$, we bound $G(k)$ below relative
to the point masses throughout this window. On this window, both $X$ and $Y$ satisfy the
estimates of Appendix~\ref{pfa:smoothing}, with multiplier depending only on
$\Omega,L_0$.
Take an integer $\ell_0\asymp N/(1+z)$, small enough that
$\ell_0\le d/2$; such an $\ell_0$ exists because $b-a\ge1$ gives
$d\ge cN$.
In the monotone coupling of Lemma~\ref{pfa:coupling},
\[
 G(k)=\PFprob(X\le k<Y)
 \ge\PFprob(k-\ell_0<X\le k)-\PFprob(Y-X<\ell_0),
\]
and also
\[
 G(k)\ge\PFprob(k<Y\le k+\ell_0)-\PFprob(Y-X<\ell_0).
\]
Lemma~\ref{pfa:tilt} compares the masses within these short intervals,
while \eqref{pfa:displacement} bounds the subtracted term by $e^{-cN}$.
The latter is negligible relative to the moderate probabilities.
We obtain, uniformly for $k\in I_N$,
\begin{equation*}
 G(k)\ge c_{\Omega,L_0}\frac{N}{1+z}
                  (p_X(k)+p_Y(k))
       \ge e^{-B_{\Omega,L_0}z^2}.
\end{equation*}

Apply Proposition~\ref{pfa:retained} to both wreath subgroups with
reference function $G(k)$. On the common character event, the sum of
their retained absolute corrections is less than $G(k)/2$ for every
$k\in I_N$, if $\varepsilon$ is sufficiently small.
For both groups, $u,v\asymp\sqrt N$, so the stronger part of
Lemma~\ref{pfa:fpr} gives
\[
 \gamma_m\le C\exp(-c\Gamma z^2\log N)+Ce^{-c\sqrt N}.
\]
The full degree support has at most $\binom N2+1\le N^2$ cutoffs.
Use \eqref{pfa:residual-L2}, Chebyshev, and a union bound over them.
The probability that the two residuals together exceed
$\tfrac12\min_{k\in I_N}G(k)$ is at most
\begin{equation*}
 C N^2 e^{2B_{\Omega,L_0}z^2}
       \left(e^{-c\Gamma z^2\log N}+e^{-c\sqrt N}\right)
 \le Ce^{-cz^2}.
\end{equation*}
Thus all coefficient inequalities hold simultaneously on $I_N$
except for shapes in an event of probability $Ce^{-cz^2}$.
The graded mixture leaves $I_N$ with probability $Ce^{-cz^2}$,
completing this regime.

The constants are fixed in Appendix~\ref{pfa:constants}. With
$z^2=\varepsilon^2N^{1/3}$, both regimes fail with probability at most
$Ce^{-cz^2}$, which proves Theorem~\ref{pfa:main}.

The argument for close means compares all cutoffs in its window on the
same set of shapes.
\begin{corollary}[Simultaneous positivity on a central window]
\label{pfa:simultaneous-window}
There are absolute constants $A,\kappa,C,c>0$ such that, whenever
$2\le a<b$, $N=ab$, and $b-a\le\kappa N^{1/6}$, the interval
\[
 I_{a,b}=[\mu_X-AN^{7/6},\ \mu_Y+AN^{7/6}]\cap\mathbb Z
\]
has the following property. The shapes $\lambda\vdash N$ that satisfy
both
\[
 c_{\lambda,k}\ge0\quad(k\in I_{a,b}),\qquad
 \PFprob(T_\lambda\notin I_{a,b})+
 \PFprob(S_\lambda\notin I_{a,b})\le Ce^{-cN^{1/3}}
\]
have Plancherel probability at least $1-Ce^{-cN^{1/3}}$.
\end{corollary}
\begin{proof}
Use the fixed constants $\varepsilon,\Omega,L_0$ from the proof of
Theorem~\ref{pfa:main}, and take $\kappa=\Omega\varepsilon$ and
$A=L_0\varepsilon$. Since $b\ge\sqrt N$ and
$d\le N(b-a)/4$, the hypothesis places the parameters in the
case of close means. The proof there establishes all coefficient
inequalities on $I_{a,b}$ outside an event of probability
$Ce^{-cN^{1/3}}$. It also gives
$\PFprob(X\notin I_{a,b})+\PFprob(Y\notin I_{a,b})
\le Ce^{-cN^{1/3}}$.
This sum is the expectation of the conditional tail sum in the statement.
Markov's inequality at threshold $e^{-cN^{1/3}/2}$ and a union bound
prove the result after adjusting $C,c$.
\end{proof}

\subsection{Faster rates when $b$ is much larger than $a$}\label{pfa:support-refinement}
Beyond the target support, its cumulative distribution is one and a
negative coefficient is impossible. The source mass below this endpoint
therefore bounds failures; its Plancherel average is a tail of $Y$ in
\eqref{pfa:XY}.

\begin{theorem}[A support bound for signs and filtered loss]
\label{pfa:support-tail}
For $1\le a\le b$, put $N=ab$ and
\begin{equation*}
 D_+=bc_a+c_b,\qquad
 \eta_{a,b}=\PFprob(Y<D_+),\qquad
 R_\lambda=F_{S,\lambda}(D_+-1).
\end{equation*}
Then every $\lambda\vdash N$ satisfies
\begin{equation}\label{pfa:support-conditional}
 \max(V_\lambda,D_\lambda)\le R_\lambda,
 \qquad \PFexp_{\PFPl_N}R_\Lambda=\eta_{a,b}.
\end{equation}
In particular,
\begin{align}
 \max\{\PFQ_{a,b}(c<0),\Delta_{a,b}\}
 &\le\min\{Ce^{-cN^{1/3}},\eta_{a,b}\},\label{pfa:support-minimum}\\
 \PFprob_{\PFPl_N}\bigl(\max(V_\Lambda,D_\Lambda)>u\bigr)
 &\le\eta_{a,b}/u\qquad(u>0).\label{pfa:support-quenched}
\end{align}
There is an explicit filtered comparison with normalized dimension
loss exactly $\eta_{a,b}$ from each module; the optimal loss
$\Delta_{a,b}$ of Theorem~\ref{pfa:repair-theorem} may be smaller.
\end{theorem}

Hoeffding's inequality and integer-tuple counting bound this scalar
tail. The proofs and boundary cases are in
Appendix~\ref{pfa:support-estimates}.

\begin{corollary}[Exponential and entropy rates]\label{pfa:support-rates}
For $a\ge3$ and $b\ge6a$,
\begin{equation*}
 \max\{\PFQ_{a,b}(c<0),\Delta_{a,b}\}
 \le\eta_{a,b}\le e^{-8N/2187}.
\end{equation*}
For $b\ge a\ge3$,
\begin{equation}\label{pfa:support-entropy-simple}
 \eta_{a,b}\le
 \min\left\{1,\left[e^2\left(\frac ab+\frac1a\right)\right]^{N-1}\right\}.
\end{equation}
Consequently, if $m_*:=\min(a,b/a)\to\infty$, then
\[
 \log\eta_{a,b}\le-(N-1)\log m_*+O(N).
\]
In particular, for $b\asymp a^2$ with $a\to\infty$,
\begin{equation}\label{pfa:support-square}
 \max\{\PFQ_{a,b}(c<0),\Delta_{a,b}\}
 \le\exp\bigl[-(1/3+o(1))N\log N\bigr].
\end{equation}
\end{corollary}

\section{Positivity on explicit shape families}\label{app:moments}
Theorem~\ref{pfa:main} is a statement about typical shapes. This section proves the conjecture
outright on explicit families, using the exact conditional means and variances.
The means of $T_\lambda$ and $S_\lambda$ are explicit character
values, and for fixed $a$ their variances are $O(b^3)$
(Theorem~\ref{thm:variance}). Whenever a shape family separates each
mean from the opposite support endpoint by order $b^2$, a one-sided
Chebyshev bound therefore compares the cumulative functions at every
degree. Width and height families have this separation; for other
families the same moments locate positive intervals.
Write
$r_\lambda(\rho)=\chi^\lambda(\rho1^{N-|\rho|})/d_\lambda$ when the
specified nontrivial cycle type fits in $S_N$. In particular,
$x_\lambda=r_\lambda(2)$ and $r_j^\lambda=r_\lambda(2^j)$.
We omit the index $\lambda$ when it is fixed.

\begin{proposition}[Exact conditional means]\label{prop:means}
For every $\lambda\vdash ab$,
\begin{align}
 \mu_T:=\E T_\lambda
 &=\frac{bc_a}{2}(1-x_\lambda)+\frac{c_b}{2}(1-r_a^\lambda),\label{eq:meanT}\\
 \mu_S:=\E S_\lambda
 &=\frac{ac_b}{2}(1-x_\lambda)+\frac{c_a}{2}(1-r_b^\lambda).\label{eq:meanS}
\end{align}
Also
\begin{equation}\label{eq:contentratio}
 x_\lambda=\frac{n(\lambda')-n(\lambda)}{c_N}.
\end{equation}
\end{proposition}
The proof is in Appendix~\ref{prob:mean-derivation}.

Write $\sigma_T^2$ and $\sigma_S^2$ for the variances of $T_\lambda$
and $S_\lambda$. They have explicit character expressions
(Theorem~\ref{thm:exactvariance}), and the uniform estimate
\eqref{eq:coarsevariance} gives
$\sigma_T\sigma_S\le4a^3b^3$ for $b\ge a\ge2$.

\subsection{Support and moment criteria}\label{sec:support}
Support bounds settle thresholds outside the overlap of the two degree
distributions. For a partition $\lambda$, define
\begin{equation}\label{eq:eta}
 \eta_m(\lambda)=\sum_{i\ge1}\left\lfloor\frac{i-1}{m}\right\rfloor\lambda_i.
\end{equation}
Recall $D_+=bc_a+c_b$.

\begin{theorem}[Support bounds]\label{thm:support}
For every $\lambda\vdash ab$,
\begin{align*}
 \eta_b(\lambda)&\le T_\lambda\le D_+-\eta_b(\lambda'),\\
 \eta_a(\lambda)&\le S_\lambda\le ac_b+c_a-\eta_a(\lambda').
\end{align*}
\end{theorem}
The proof is in Appendix~\ref{prob:support-calculations}.

Fusion and a one-variable expansion sharpen the upper bounds when the
first row is long.
\begin{corollary}[Upper support from the shape]\label{cor:depth-support}
For $\lambda\vdash N=ab$ of depth $r=N-\lambda_1$,
\[
 T_\lambda,S_\lambda
 \le\min\{c_N-n(\lambda'),\ r(a+b-2)\}.
\]
If $r\le a\le b$, the second bound can be decreased to
$r(a+b-2)-c_r$. At every integer cutoff at or above any of these
common upper bounds, $[q^ks_\lambda]F_{a,b}=0$.
\end{corollary}
The proof is in Appendix~\ref{prob:support-calculations}.
For $\lambda=(N-r,\nu)$,
$c_N-n(\lambda')=Nr-r(r+1)/2-n(\nu')$.
At fixed $a,r$, the depth bound confines nonzero
coefficients to degrees of order $b$.

Set $L_\lambda=\eta_a(\lambda)$ and
\[
 U_\lambda=\min\{D_+-\eta_b(\lambda'),\
                 c_N-n(\lambda'),\ r(a+b-2)\},
 \qquad r=N-\lambda_1.
\]
If $L_\lambda\ge U_\lambda$, every coefficient of
$[s_\lambda]F_{a,b}$ is nonnegative by support separation. Otherwise
only the integer thresholds $L_\lambda\le k<U_\lambda$ need
comparison.

\subsubsection{A one-sided probability test}\label{sec:cantelli}
Within the support overlap, the product of the two margins from the
means controls the cumulative comparison.
\begin{lemma}[A Cantelli comparison]\label{lem:cantelli}
Let $T,S$ have means $\mu_T,\mu_S$ and standard deviations $\sigma_T,\sigma_S$.
If $\mu_T<k<\mu_S$, then
\begin{equation*}
 \Prob(T\le k)-\Prob(S\le k)
 \ge
 \frac{(k-\mu_T)^2(\mu_S-k)^2-\sigma_T^2\sigma_S^2}
 {\bigl(\sigma_T^2+(k-\mu_T)^2\bigr)
  \bigl(\sigma_S^2+(\mu_S-k)^2\bigr)}.
\end{equation*}
For integer-valued $T,S$ and integer $k$, $k-\mu_T$ in this formula may
be replaced by $k+1-\mu_T$, provided both displayed margins are positive.
\end{lemma}
\begin{proof}
For a centered variable $\xi$ with variance $\sigma^2$ and $s>0$,
Markov's inequality applied to $(\xi+\sigma^2/s)^2$ on $\{\xi\ge s\}$
gives $\Prob(\xi\ge s)\le\sigma^2/(\sigma^2+s^2)$.
Apply this inequality to the upper tail of $T$ and the lower tail of
$S$. Subtracting both bounds from one gives the stated expression.
For integer-valued $T$, $\{T>k\}=\{T\ge k+1\}$, giving the stated
lattice improvement.
\end{proof}

The exact variances in Theorem~\ref{thm:exactvariance} give a rational
criterion. For an integer $k$ with $k+1>\mu_T$ and $k<\mu_S$,
\begin{equation}\label{eq:exactcantelli}
 \bigl((k+1-\mu_T)(\mu_S-k)\bigr)^2
 \ge\sigma_T^2\sigma_S^2
 \quad\Longrightarrow\quad [q^ks_\lambda]F_{a,b}\ge0.
\end{equation}
A strict inequality gives a strictly positive coefficient;
Example~\ref{ex:exactmoment} certifies one coefficient inside a
support overlap in this way.
The concavity of $(k-\mu_T)(\mu_S-k)$ reduces the comparison at all
degrees to the two endpoints of the support overlap.

\begin{theorem}[Complete support--moment comparison]\label{thm:interval}
Suppose $S\ge L$, $T\le U$, and $\mu_T<L\le U<\mu_S$. If
\begin{equation}\label{eq:intervaltest}
 \min\{(L-\mu_T)(\mu_S-L),\ (U-\mu_T)(\mu_S-U)\}
 \ge\sigma_T\sigma_S,
\end{equation}
then $\Prob(T\le k)\ge\Prob(S\le k)$ for every real threshold $k$.
Applied to the laws \eqref{eq:laws}, it proves
$[s_\lambda]F_{a,b}\in\N[q]$.
\end{theorem}
\begin{proof}
Outside $[L,U]$, the support bounds give the comparison. Inside it,
$(k-\mu_T)(\mu_S-k)$ is a concave quadratic, so its minimum occurs at an
endpoint. Apply Lemma~\ref{lem:cantelli}.
\end{proof}

\subsection{Width and height families}\label{sec:width}
A width bound separates the source support from the target mean by
order $b^2$. The conditional standard deviations are $O(b^{3/2})$, so
the support--moment criterion eventually applies at every degree.
\begin{recalled}{Theorem~\ref{thm:width}}[precise form]
Fix integers $a\ge2$ and $w\ge1$. Put
\[
 g=\frac{2a/w-1+(-1/w)^a}{4},\qquad
 h=\frac{a(1+1/w)-2}{4}.
\]
If $g,h>0$, define
\begin{equation}\label{eq:explicitB}
 B(a,w)=\left\lceil\max\left\{
 a,4,\frac{2(c_a+2a+w+1)}g,
 \frac{2(c_a+a+w+1)}h,\frac{16a^3}{gh}
 \right\}\right\rceil.
\end{equation}
For every $b\ge B(a,w)$ and every $\lambda\vdash ab$ of width at most $w$,
$[s_\lambda]F_{a,b}\in\N[q]$.
In particular, $g,h>0$ for $w\le2a-1$, and for $w\le2a$ if $a$ is
even, so the conclusion holds in these cases.
\end{recalled}
The proof is in Appendix~\ref{prob:width-proof}.

For $a=6$, sharper variance bounds give the smaller thresholds of
Theorem~\ref{thm:explicit}.

Height bounds give the same separation for families whose first row
can grow linearly in $b$.
\begin{corollary}[Complete positivity at large height]\label{cor:height}
Fix $a\ge2$ and a real $h\le a$. Suppose
\[
 h>\max\{1,\sqrt{a/2}\}\quad\text{if $a$ is even},
 \qquad h>\sqrt a\quad\text{if $a$ is odd}.
\]
For all sufficiently large $b$, depending only on $a,h$, every
$\lambda\vdash ab$ with $\ell(\lambda)\ge hb$ satisfies
$[s_\lambda]F_{a,b}\in\N[q]$.
\end{corollary}
The proof is in Appendix~\ref{prob:width-proof}.
For $a=6$, Theorem~\ref{thm:explicit} gives the explicit
range $b\ge10240$ and $\ell(\lambda)\ge\lceil7b/4\rceil$.

\subsection{Positive intervals on general shapes}\label{sec:bulk}
Overlapping supports can still leave a middle interval where the target
cumulative probability is near one and the source cumulative probability
is near zero.
\begin{theorem}[A conditional macroscopic interval]\label{thm:bulk}
Fix $a\ge2$ and let $\lambda_b\vdash ab$ have
$x_{\lambda_b}\to x<1$. If
\[
 \frac{1-x^a}{4}<u<\frac{a(1-x)}4,
 \qquad k_b/b^2\to u,
\]
then
\[
 \frac{[q^{k_b}s_{\lambda_b}]F_{a,b}}{d_{\lambda_b}}\longrightarrow1.
\]
In particular these coefficients are positive for all
sufficiently large $b$.
\end{theorem}
\begin{proof}
Equations~\eqref{eq:meanT}--\eqref{eq:meanS} and
\eqref{eq:transpower} give
$\mu_T/b^2\to(1-x^a)/4$ and
$\mu_S/b^2\to a(1-x)/4$. The variance bound divided by $b^4$ tends to
zero. Hence the first cumulative probability in \eqref{eq:cdf} tends
to one and the second to zero. The interval is nonempty because
$1-x^a<a(1-x)$ for $-1\le x<1$.
\end{proof}
For $a=6$, Corollary~\ref{cor:bulkfinite} gives explicit degree windows
and a lower bound
$d_\lambda/2$ on the coefficients.

The Cantelli criterion gives strict positivity closer to the means:
a margin of order $b$ at one end suffices because the other margin has
order $b^2$, while $\sigma_T\sigma_S=O(b^3)$.
\begin{corollary}[Positive intervals near the conditional means]
\label{cor:linear-margins}
Fix $a\ge2$ and let $\lambda_b\vdash ab$ satisfy
$x_{\lambda_b}\to x<1$. Put
\[
 G_a(x)=\frac{a(1-x)-1+x^a}{4},\qquad
 K_a=\sqrt{\frac{7a(9a+5)}{162}}.
\]
For every $c>K_a/G_a(x)$ and all sufficiently large $b$,
\[
 [q^ks_{\lambda_b}]F_{a,b}>0
 \quad\text{whenever}\quad
 \lceil\mu_T+cb\rceil\le k\le\lfloor\mu_S-cb\rfloor.
\]
\end{corollary}
\begin{proof}
The mean calculation in Theorem~\ref{thm:bulk} gives
$(\mu_S-\mu_T)/b^2\to G_a(x)>0$.
In \eqref{eq:mastervariance}, $I(a,b)=O_a(b)$,
$O(a,b)/b^3\to(9a+5)/18$, and $I(b,a)/b^3\to7a/9$;
the source outer term is bounded by $c_a/2$. Hence
\[
 \limsup_{b\to\infty}\frac{\sigma_T\sigma_S}{b^3}\le K_a.
\]
At each endpoint of the asserted interval,
$(k+1-\mu_T)(\mu_S-k)/b^3\to cG_a(x)>K_a$.
By concavity, the margin product is minimized at an endpoint.
The strict form of \eqref{eq:exactcantelli} proves the claim.
\end{proof}
For hooks of growing depth, the exact variances of
Theorem~\ref{thm:exactvariance} replace $K_a$ by the limit of
$\sigma_T\sigma_S/b^3$ and so sharpen the constant $c$
(Theorem~\ref{thm:hookinterval}); for $a=6$ and the hooks $(5b,1^b)$
the margin $b/5$ suffices for all sufficiently large $b$ (Corollary~\ref{cor:growinghookinterval}).

\subsection{The whole-shape question}\label{sec:whole-shape}
Theorems~\ref{pfa:main} and~\ref{thm:width} approach the conjecture from two sides, typical shapes
at sampled degrees and every degree on special families. This subsection records what each side says
about an arbitrary shape at every degree.
By integrality, a negative coefficient
of $[s_\lambda]F_{a,b}$ forces $V_\lambda\ge1/(2d_\lambda)$.
The dimension bound $d_\lambda\le\sqrt{N!}$ is too large to convert
the rate $e^{-cN^{1/3}}$ into a vanishing bound on the Plancherel probability that a shape has a
negative coefficient.

Theorem~\ref{pfa:main} weights each shape by $d_\lambda^2$. If instead every shape and degree is
counted once, the
support bounds and the exact means still make negative coefficients rare, because
every degree between the target endpoint $D_+$ and the top of the source support
carries a strictly positive coefficient.
\begin{corollary}[Unweighted count of negative coefficients]\label{cor:unweighted-count}
For integers $2\le a<b$, let $B$ and $P$ be the numbers of negative and of strictly
positive coefficients $[q^ks_\lambda]F_{a,b}$, over all $\lambda\vdash ab$ and all
$k\ge0$. Then $B+P>0$ and
\[
 \frac{B}{B+P}\le\min\Bigl\{1,\ \frac2a+\frac{2(a-1)}{b-1}\Bigr\}.
\]
\end{corollary}
\begin{proof}
Let $p(N)$ be the number of partitions of $N$. By Theorem~\ref{thm:support},
$T_\lambda\le D_+$, so \eqref{eq:cdf} gives
$[q^ks_\lambda]F_{a,b}=d_\lambda(1-\Prob(S_\lambda\le k))\ge0$ for $k\ge D_+$.
Hence every negative coefficient has $k<D_+$, and $B\le p(N)D_+$. Let $m_\lambda$
be the largest value of $S_\lambda$. For $D_+\le k<m_\lambda$ the same identity
gives a strictly positive coefficient, and $m_\lambda\ge\mu_{S,\lambda}$, so
\[
 P\ge\sum_{\lambda\vdash N}(m_\lambda-D_+)_+
  \ge\sum_{\lambda\vdash N}\mu_{S,\lambda}-p(N)D_+.
\]
By \eqref{eq:contentratio}, $x_{\lambda'}=-x_\lambda$, so $\sum_\lambda x_\lambda=0$,
and $r_b^\lambda\le1$ since it is a normalized character value. Summing
\eqref{eq:meanS} over $\lambda$ therefore gives $\sum_\lambda\mu_{S,\lambda}\ge p(N)ac_b/2$.
If $ac_b/2\le D_+$, only the bound $1$ is claimed. Otherwise
$P\ge p(N)(ac_b/2-D_+)>0$, and since $B\le p(N)D_+$ and $B/(B+P)$ increases with $B$,
\[
 \frac{B}{B+P}\le\frac{D_+}{D_+ + (ac_b/2-D_+)}=\frac{2D_+}{ac_b}
 =\frac2a+\frac{2(a-1)}{b-1}.
\]
Finally, summing \eqref{eq:cdf} over $k$ and over $\lambda$ with weights $d_\lambda$
gives $\sum_\lambda d_\lambda(\mu_{S,\lambda}-\mu_{T,\lambda})$, which equals
$N!(a-1)(b-1)(b-a)/4$ by \eqref{eq:meanT}, \eqref{eq:meanS}, and
$\sum_\lambda d_\lambda\chi^\lambda(g)=0$ for $g\ne1$. This is positive for $a<b$,
so some coefficient is nonzero and $B+P>0$.
\end{proof}
For $b=a^2$ the bound is $2/a+2/(a+1)<4N^{-1/3}$, so the negative coefficients are a
vanishing fraction of the nonzero ones as $a\to\infty$ and $b/a\to\infty$. The
positive coefficients counted here lie above the target support, so the sign pattern below $D_+$
is untouched.

For general shapes, the moment criteria certify the intervals of Corollary~\ref{cor:linear-margins},
and the thresholds inside the support overlap remain open.

\section{The rectangular conjecture}
\label{pfa:qt}
Both arguments of Section~\ref{pfa:overview} extend to Bergeron's rectangular conjecture
\citep[Conjecture~4]{bergeron2017foulkes}, which replaces the inner factor $H_a$ by the modified
Macdonald polynomial of a rectangle and so carries a second grading. An equivariant bijection preserving this grading requires equal
multiplicities in each shape and $t$-degree after forgetting the
$q$-degree. The rectangular plethysms agree at $q=1$, so the matching
argument of Section~\ref{pfa:overview} applies within each such fiber,
and the averaged degree laws bound the dimension loss.

Our normalization of the modified Macdonald polynomial is
\[
 \widetilde H_\mu[X;q,t]
 =t^{n(\mu)}J_\mu\left[\frac{X}{1-t^{-1}};q,t^{-1}\right],
\]
where $J_\mu$ is the integral Macdonald form. It is the normalization of
\citet{bergeron1999identities} and \citet{haiman2001hilbert}; see also
\citet[Chapter~VI, (8.1') and (8.3)]{macdonald1995}. In particular
$\widetilde H_{(n)}(X;q,t)=H_n(X;q)$.

Let $r\ge1$, $2\le a<b$, and now $N=rab$. Set
\begin{align}
 \mathcal T^{(r)}&=H_b[\PFH_{(a^r)}(X;q,t)],&
 \mathcal S^{(r)}&=H_a[\PFH_{(b^r)}(X;q,t)],\label{pfa:qtmodules}\\
 \mathcal F^{(r)}_{a,b}
 &=\frac{\mathcal T^{(r)}-\mathcal S^{(r)}}{1-q}
   =\sum_{\lambda,k,j}c^{(r)}_{\lambda,k,j}s_\lambda q^kt^j.
 \label{pfa:qtF}
\end{align}
Schur positivity of $\mathcal F^{(r)}_{a,b}$ is the rectangular
conjecture for this pair of rectangles. By Haiman's $n!$ theorem
\citep{haiman2001hilbert}, $\PFH_\mu$ is the bigraded character of a
module that is regular when the grading is forgotten, so both numerators
have nonnegative multiplicities. The specializations
\cite[\S2, equations (13) and (16)]{bergeron2017foulkes} give
\begin{equation}\label{pfa:qt-specializations}
 \PFH_{(a^r)}(X;1,t)=H_r(X;t)^a,\qquad
 \PFH_{(a^r)}(X;q,1)=H_a(X;q)^r.
\end{equation}
Thus $\mathcal T^{(r)}(1,t)=\mathcal S^{(r)}(1,t)=H_r(X;t)^{ab}$.

For each shape and $t$-degree, the multiplicities in
\eqref{pfa:qtmodules} therefore have the same total over all $q$-degrees,
\begin{equation*}
 m_{\lambda,j}=[s_\lambda t^j]H_r(X;t)^{ab},\qquad
 \sum_jm_{\lambda,j}=d_\lambda.
\end{equation*}
Define
\begin{equation*}
 w(\lambda,j)=\frac{d_\lambda m_{\lambda,j}}{N!},\qquad
 D^{(r)}_{\lambda,j}
 =\frac{\sup_k(-c^{(r)}_{\lambda,k,j})_+}{m_{\lambda,j}},\qquad
 \Delta^{(r)}_{a,b}=\PFexp_wD^{(r)}_{\Lambda,J}.
\end{equation*}
Fibers with $m_{\lambda,j}=0$ have probability zero, and we set their
defect to zero. The shape marginal of $w$ is $\PFPl_N$.

\begin{theorem}[A comparison keeping the second grading]
\label{pfa:qt-theorem}
The two bigraded modules with characters \eqref{pfa:qtmodules} have
bigraded submodules of common normalized codimension
$\Delta^{(r)}_{a,b}$, with an equivariant isomorphism that preserves
$t$-degree and the increasing $q$-filtration, and the divided
difference of their characters is Schur positive over $\PFN[q,t]$.
This codimension is optimal, and so is the failure probability of the
corresponding optimal coupling that preserves the shape and the
$t$-degree. Moreover,
\begin{equation}\label{pfa:qt-repair}
 \boxed{\quad
 \Delta^{(r)}_{a,b}
 \le2\exp\left(-\frac{N(b-a)^2}{256b^2}\right).\quad}
\end{equation}
At fixed $a,b,r$, $\Delta^{(r)}_{a,b}=0$ is equivalent to every
coefficient of \eqref{pfa:qtF} being nonnegative.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{pfa:matching} separately within each
$(\lambda,j)$ fiber. The unmatched multiplicity is
$m_{\lambda,j}D^{(r)}_{\lambda,j}$, an integer. Matching a pair of
$q$-degrees $x\le y$ contributes
$s_\lambda t^j(q^x+\cdots+q^{y-1})$.
Proposition~\ref{pfa:matching} gives optimality.

By \eqref{pfa:qt-specializations}, the $q$-degree laws averaged over $w$
are those of
\begin{equation*}
 X_r=\sum_{i=1}^{rb}\mathsf M_a^{(i)}+\mathsf M_b,\qquad
 Y_r=\sum_{i=1}^{ra}\mathsf M_b^{(i)}+\mathsf M_a.
\end{equation*}
Their mean separation and sums of squared uniform widths are
\begin{align*}
 d_r&=\frac{(b-a)(N-a-b+1)}4,\\
 Q_{A,r}&=rb\frac{a(a-1)(2a-1)}6
              +\frac{b(b-1)(2b-1)}6,\\
 Q_{B,r}&=ra\frac{b(b-1)(2b-1)}6
              +\frac{a(a-1)(2a-1)}6.
\end{align*}
For any cutoff $x_0$, the conditional defect is at most the conditional
$X_r$ upper tail plus the conditional $Y_r$ lower tail at $x_0$.
Averaging gives
\[
 \Delta^{(r)}_{a,b}\le\PFprob(X_r>x_0)+\PFprob(Y_r\le x_0).
\]
The optimized Hoeffding cutoff yields the sharper formula
\begin{equation*}
 \Delta^{(r)}_{a,b}
 \le2\exp\left\{-\frac{2d_r^2}
                      {(\sqrt{Q_{A,r}}+\sqrt{Q_{B,r}})^2}\right\}.
\end{equation*}
Since $N-a-b+1\ge N/4$ and $Q_{A,r},Q_{B,r}\le Nb^2/2$,
we obtain \eqref{pfa:qt-repair}.
\end{proof}

The exponent in \eqref{pfa:qt-repair} is $N(b-a)^2/b^2=r(a/b)(b-a)^2$;
it grows when $b-a$ or $r$ does.

The target support also controls sampled signs over the full
$q$-degree range. Sample $(\Lambda,J)$ with law $w$, and then sample
a $q$-degree $K$ from its target or source multiplicity with equal
probabilities. This law is the bigraded Plancherel mixture.
\begin{corollary}[A support bound for bigraded signs]\label{pfa:qt-support}
Put $D_r=rb c_a+c_b$, $\eta_r=\PFprob(Y_r<D_r)$, and
$M_r=ra(b-1)+a-1$. For the bigraded Plancherel mixture,
\[
 \max\{\PFprob(c^{(r)}_{\Lambda,K,J}<0),\Delta^{(r)}_{a,b}\}
 \le\eta_r
 \le\min\left\{1,
 \frac{\binom{D_r+M_r-1}{M_r}}{(b!)^{ra}a!}\right\}.
\]
For $a\ge3$,
\[
 \eta_r\le\min\left\{1,
 \left[e^2\left(\frac ab+\frac1{ra}\right)\right]^{M_r}\right\}.
\]
If $b\ge6a\ge18$, then $\eta_r\le e^{-8N/2187}$ for every $r\ge1$.
If $b\asymp ra^2$, $ra\to\infty$, and $a\ge3$, then
\[
 \log\eta_r\le-N\log(ra)+O(N).
\]
In particular, at fixed $a\ge3$ and $b\asymp ra^2$ the last bound gives
$\eta_r\le\exp[-(1/2+o(1))N\log N]$ as $r\to\infty$.
\end{corollary}
The proof is in Appendix~\ref{pfa:support-estimates}.

For rectangles with $r$ fixed and $b-a$ bounded, a decaying bound would need estimates after
conditioning on the $t$-degree, which neither specialization supplies.

\begin{aiusage}
The results in this paper were developed through extensive use of AI
assistants in sustained mathematical discussion, including failed
attempts, counterexamples, audits, and repairs. AI assistants also helped
with exact computations, proof checks, and exposition. The external
representation-theoretic results are cited at their points of use.
\end{aiusage}
\aiacknowledgements

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\renewcommand{\contentsname}{Appendix contents}
\bigskip
\noindent\begin{minipage}{\linewidth}
\tableofcontents
\end{minipage}
\endgroup

\section{Character and support estimates for probabilistic positivity}\label{app:probability}
The proof of Theorem~\ref{pfa:main} in Section~\ref{pfa:proof} needs the character corrections to
be small relative to the averaged cumulative gap, and that gap can itself be small. An absolute
error bound would erase it, so every estimate in this appendix keeps the degree density as a factor
when summing the character corrections. The support tails of
Section~\ref{pfa:support-refinement} are proved at the end.
\begin{lemma}[Three distribution-free facts]\label{pfa:elementary}
Let $P,Q$ be finitely supported integer probability laws, and put
$g=F_P-F_Q$, $E=\{k:g(k)<0\}$, and $D=\sup_k(-g(k))_+$.
For any real $t$,
\begin{align}
 P(E)&\le 1-F_P(t)+F_Q(t),\label{pfa:target-sign}\\
 D&\le Q(E).\label{pfa:defect-mass}
\end{align}
For any real $L\le R$, if $g(k)<0$ for an integer $k\in[L,R]$, then
\begin{equation}\label{pfa:band-obstruction}
 (1-F_P(L))+F_Q(R)>1.
\end{equation}
\end{lemma}
\begin{proof}
The part of $P(E)$ above $t$ is at most $1-F_P(t)$. On the remaining
part, $F_P(K)<F_Q(K)\le F_Q(t)$. For $K\sim P$,
$P(F_P(K)<x)\le x$, which proves \eqref{pfa:target-sign}.

For \eqref{pfa:defect-mass}, suppose $D>0$, and take $k_*$ with
$g(k_*)=-D$. Let $j<k_*$ be the last cutoff where $g(j)\ge0$,
allowing the formal initial cutoff before the support. Every
$j<\ell\le k_*$ belongs to $E$, and
\[
 D\le g(j)-g(k_*)
 =\sum_{j<\ell\le k_*}(Q\{\ell\}-P\{\ell\})
 \le Q(E).
\]
Finally, throughout $[L,R]$,
$g(k)\ge F_P(L)-F_Q(R)$, which proves
\eqref{pfa:band-obstruction}.
\end{proof}

In particular, \eqref{pfa:defect-mass} implies $D_\lambda\le2V_\lambda$, so the bounds on
$D_\lambda$ in Section~\ref{pfa:overview} follow from those on $V_\lambda$.

\subsection{Growing character moments and a uniform spectral remainder}
\label{pfa:characters}
The cutoff grows with $N$, so estimates for fixed conjugacy classes
do not suffice. Plancherel moments control the retained classes,
while wreath-subgroup intersection bounds control the residual
$\mathcal R_m$ of Section~\ref{pfa:proof}.

A reduced cycle type $\nu=(\nu_1,\ldots,\nu_\ell)$ has parts at least
two. Write
\[
 s=|\nu|,\qquad r=\sum_i(\nu_i-1)=s-\ell,\qquad
 z_\nu=\prod_{j\ge2}j^{m_j}m_j!,
\]
where $m_j$ is the number of parts equal to $j$; we call $r$ the index
of $\nu$. Thus $r+1\le s\le2r$, and the class $C_\nu$ of $S_N$ of type
$\nu1^{N-s}$ has size $|C_\nu|=(N)_s/z_\nu$, where
$(N)_s=N(N-1)\cdots(N-s+1)$.
The normalized character is
$\rho_\nu(\lambda)=\chi^\lambda(\nu,1^{N-s})/d_\lambda$.
There are at most $2^r$ reduced types of index $r$, because subtracting
one from each part identifies them with partitions of $r$.

\begin{lemma}[A character-moment bound with growing parameters]
\label{pfa:moment}
For integers $p\ge1$ with $s\le N/2$ and $ps\le N$,
\begin{equation*}
 \boxed{\quad
 \|\rho_\nu\|_{L^{2p}(\PFPl_N)}
 \le (7\sqrt{ps})^sN^{-s/2}.\quad}
\end{equation*}
If these conditions hold for all $r<m$, then, except on an event of
probability at most $4\cdot16^{-p}$, simultaneously for all such types,
\begin{equation}\label{pfa:good-characters}
 |\rho_\nu(\Lambda)|\le(14\sqrt{ps})^sN^{-s/2}.
\end{equation}
\end{lemma}
\begin{proof}
The Plancherel even moment is the coefficient of the identity in the
$2p$-th power of the class sum, divided by $|C_\nu|^{2p}$.
Every label in an identity-product tuple occurs in at least two
supports. If only one factor moved a label, preceding factors would
fix it and later factors could not return its image to that label,
by bijectivity. The union of supports
therefore has size at most $M=ps$.

On a fixed set of $j$ labels there are $(j)_s/z_\nu$ permutations of
reduced type $\nu$. Dropping the identity-product constraint
after restricting the union, and cancelling the centralizer factors,
gives
\[
 \PFexp\rho_\nu^{2p}
 \le\frac{\sum_{j\le M}\binom Nj j^{2M}}{(N)_s^{2p}}.
\]
For $j\le M\le N$, set $h=M-j$. The elementary factorial bound gives
\[
 \frac{N^j j^{2M}}{j!}
 \le e^M N^j j^{2M-j}
 \le e^M N^M M^M(M/N)^h
 \le e^M N^M M^M.
\]
There are at most $M+1$ summands. Taking $2p$-th roots, using
$(N)_s\ge(N/2)^s$ and $(M+1)^{1/(2p)}\le2^s$, yields
$(4\sqrt e\sqrt{ps})^sN^{-s/2}$, which is less than the stated bound.

Markov's inequality gives failure probability at most $2^{-2ps}$
for an individual type in \eqref{pfa:good-characters}. Summing by
index and using $s\ge r+1$ bounds the total by
$\sum_{r\ge1}2^r2^{-2p(r+1)}\le4\cdot16^{-p}$.
This probability bound is independent of the cutoff $m$.
\end{proof}

\begin{lemma}[A centralizer bound]
\label{pfa:centralizer}
There is an absolute constant $C_0$ such that
\begin{equation*}
 z_\nu\ge s^{\ell}e^{-C_0r},\qquad
 \frac{s^{s/2}}{z_\nu}\le C_0^r r^{\,r-s/2}.
\end{equation*}
\end{lemma}
\begin{proof}
The number $\ell!/\prod_jm_j!$ counts orderings of the positive parts
$\nu_i-1$ and is at most the number of compositions of $r$, hence at
most $2^r$. Thus $z_\nu\ge\ell!/2^r$. Since
$\ell\log(s/\ell)=\ell\log(1+r/\ell)\le r$ and $\ell\le r$,
$\ell!/2^r\ge(\ell/e)^\ell2^{-r}\ge s^\ell e^{-(2+\log2)r}$.
Since $s/2-\ell=r-s/2\ge0$ and $s\le2r$, the second bound follows
after adjusting the absolute constant.
\end{proof}

The index $\operatorname{ind}(g)$ of a permutation $g$ is the sum of
its nontrivial cycle lengths minus the number of those cycles, so a
permutation of reduced type $\nu$ has index $r$. For
$H=W_{u,v}\subset S_N$, put
\[
 \gamma_m(H)=\max_{\operatorname{ind}(g)\ge m}
                  \frac{|g^{S_N}\cap H|}{|g^{S_N}|}.
\]

\begin{lemma}[A fixed-point-ratio bound for wreath products]
\label{pfa:fpr}
If $u\ge v\ge2$, $N=uv$, and $m\ge1$ is an integer with $2m<N$, then
\begin{equation}\label{pfa:fpr-exact}
 \gamma_m(H)\le
 \left(\frac{u-1}{N-2m+1}\right)^m
 +4u^2 2^{-u}.
\end{equation}
For $m\le N/4$, the first term is at most
$v^{-m}\exp(Cm^2/N)$. The same bounds hold when $v\le2u$, with an
absolute adjustment of the coefficient of $u^2 2^{-u}$.
If $r<u$, then additionally
\begin{equation}\label{pfa:base-count}
 \frac{|C_\nu\cap H|}{|C_\nu|}
 \le v^{-r}\exp(Cr^2/N)
 \qquad(2r\le N/2).
\end{equation}
\end{lemma}
\begin{proof}
The class intersection ratio is the probability that a fixed
permutation preserves a uniformly random partition into $v$ blocks
of size $u$. We may order the blocks without changing the probability.

If every block is fixed individually, choose $m$ edges in a spanning
forest of the permutation's cycles. Expose roots, then new child
vertices in turn. At most $2m$ labels are exposed. Given the blocks of
exposed labels, each required child joins its parent's block
with probability at most $(u-1)/(N-2m+1)$. The probability that every block
is fixed is at most the first term of \eqref{pfa:fpr-exact}.

If the induced permutation of blocks is nonidentity and $v\ge3$,
then $gB_i=B_j$ for some $i\ne j$. Conditional on $B_i$, $B_j$ is a
uniform $u$-subset of its complement. The probability is either zero
or $\binom{N-u}{u}^{-1}$. A union bound gives
$v(v-1)/\binom{N-u}{u}\le v^2 2^{-u}$, since $N-u\ge2u$ and $\binom{2u}{u}\ge2^u$.
For $v=2$, swapping the blocks requires every permutation cycle to
have even length. There are at most $2^u$ alternating two-colorings
among $\binom{2u}{u}$ balanced colorings.
This probability is at most $(2u+1)2^{-u}$.
For $v\le2u$ these bounds are still $O(u^2 2^{-u})$.

Finally, a nonidentity block permutation moves at least $2u$ labels
and has index at least $u$. A type of index $r<u$ can therefore occur
only in the base subgroup. Apply the same forest argument to all its
$r$ edges. The exponential forms follow from
$(1-(2m-1)/N)^{-m}\le\exp(Cm^2/N)$.
\end{proof}

\begin{lemma}[Spectral projections and the residual]
\label{pfa:residual}
The conditional degree laws of $M_{u,v}$ are the normalized traces
of orthogonal degree projections $P_k\in\PFreg[W_{u,v}]$ on each
$S_N$-irreducible. For any $y\in\PFreg[W_{u,v}]$, discard from its
normalized character expansion every class of index below $m$,
including the identity, and denote the remaining function of
$\lambda$ by $\mathcal R_m(y;\lambda)$. Then
\begin{equation}\label{pfa:residual-L2}
 \PFexp_{\PFPl_N}|\mathcal R_m(y;\Lambda)|^2
 \le\gamma_m(W_{u,v})\,\tau(y^*y),
\end{equation}
where $\tau$ is normalized regular trace. In particular the last
factor is at most one for a cumulative or tail degree projection.
\end{lemma}
\begin{proof}
Transport the orthogonal graded decomposition of the regular
$W_{u,v}$-module $R_u^{\otimes v}\otimes R_v$ to its group algebra
by an equivariant unitary isomorphism. Its projections commute with
the left action and hence belong to the right group algebra. Inducing
to $S_N$ gives the stated trace interpretation on multiplicity spaces.

Write $y=\sum_{g\in H}t_g g$. Column orthogonality gives
\[
 \PFexp_{\PFPl_N}\rho_C(\Lambda)\overline{\rho_D(\Lambda)}
 =\frac{\PFone_{\{C=D\}}}{|C|}.
\]
Here the classes of $S_N$ are inverse-closed. Cauchy--Schwarz on each
class therefore bounds the residual second moment by
\[
 \sum_{\operatorname{ind}(C)\ge m}
       \frac{|\sum_{g\in C\cap H}t_g|^2}{|C|}
 \le\gamma_m(H)\sum_{g\in H}|t_g|^2
 =\gamma_m(H)\tau(y^*y).
\]
The argument uses sums over global conjugacy classes and does not
require the degree projector to be central.
\end{proof}

For a fixed cutoff $k$, let $\phi_\nu(k)$ be the coefficient of
$\rho_\nu(\lambda)$ in the normalized character expansion of the
cumulative projection.
Let $Z$ have generating function \eqref{pfa:pgf} and mass $p_Z$.

\begin{lemma}[Exact cycle factors]\label{pfa:cycle-factor}
Suppose $r<u$ and set $t_\nu=|C_\nu\cap W_{u,v}|$.
There is a probability law $W_\nu$ with
\begin{equation}\label{pfa:W-law}
 Z\ \overset{d}=\ W_\nu+\sum_{i=1}^{\ell}U_{\nu_i-1},
\end{equation}
all summands on the right independent, provided $s\le u$.
For the cumulative projection,
\begin{equation}\label{pfa:cycle-CDF}
 \phi_\nu(k)=\frac{t_\nu}{\prod_i\nu_i}\,
                      \nabla^{r-1}p_{W_\nu}(k),
 \qquad \nabla f(k)=f(k)-f(k-1).
\end{equation}
The corresponding tail coefficient is $-\phi_\nu(k)$.
\end{lemma}
\begin{proof}
Such a permutation belongs to the base subgroup. Dividing its
graded trace by the identity trace in \eqref{eq:kappa}
gives $(1-q)^r/\prod_i[\nu_i]_q$. Summing the group-algebra
coefficients over a global class equals the sum of the graded traces
over its intersection with the subgroup, divided by the subgroup
order. Thus its mass coefficient has generating function
\[
 t_\nu g_{u,v}(q)\frac{(1-q)^r}{\prod_i[\nu_i]_q}.
\]
We justify the positive factorization, including repeated cycles.
Sort $\nu_1\ge\cdots\ge\nu_\ell$. At stage $i$, select an unused
multiple $L_i$ from $\nu_i,2\nu_i,\ldots,i\nu_i$.
At most $i-1$ choices were used, and $i\nu_i\le s$.
The selected lengths are distinct and at most $s\le u$, so all their
uniform factors are available in a single inner block. If
$L_i=d_i\nu_i$, factor
$U_{L_i-1}\overset d= U_{\nu_i-1}+\nu_iU_{d_i-1}$.
These factorizations prove \eqref{pfa:W-law}; the remaining dilated uniform factors
are positive convolution kernels. As
$\PFexp q^{U_{\nu_i-1}}=[\nu_i]_q/\nu_i$, the mass coefficient is
$t_\nu\nabla^rp_{W_\nu}/\prod_i\nu_i$.
Cumulative summation proves \eqref{pfa:cycle-CDF}.
The total of a nonidentity class coefficient is zero, giving the
tail statement.
\end{proof}

\subsection{Relative smoothing on a growing moderate window}
\label{pfa:smoothing}
The retained class corrections are finite differences of the averaged
law (Lemma~\ref{pfa:cycle-factor}). To compare them with the density
$p_Z$ on a moderate-deviation window, we tilt $Z$ to the window and
use the log-concavity of the tilted uniform factors.

Assume $v\le2u$, $u,v\ge2$, $N=uv$, and put
$\sigma=u\sqrt N$. Then $\PFvar Z\asymp\sigma^2$, every underlying
uniform has width at most $2u$, and $\sigma\ge N/\sqrt2$. The
comparison constants may depend on a fixed window multiplier $L$, but
not on the block sizes.

\begin{lemma}[Tilted point probabilities and tails]\label{pfa:tilt}
Let $z\ge1$ with $z=o(\sqrt N)$. For integers satisfying
$|k-\PFexp Z|\le L\sigma z$, exponential tilting of $Z$ to mean $k$,
with parameter $\theta_k$, gives
\begin{align}
 |\theta_k|&\le C_L z/\sigma,&
 \PFvar_{\theta_k}Z&\asymp\sigma^2,\label{pfa:theta}\\
 c_L\sigma^{-1}e^{-I(k)}&\le p_Z(k)
                    \le C_L\sigma^{-1}e^{-I(k)},&
 I(k)&\le C_Lz^2,\label{pfa:tilt-density}
\end{align}
where $I$ is the Legendre transform of $\log\PFexp e^{\theta Z}$,
and $|I'(x)|\le C_Lz/\sigma$ in this window.
Probabilities at points within distance $c\sigma/(1+z)$ of each other
are consequently comparable, after enlarging the window multiplier
by a fixed amount.

If $k_+=\lceil\PFexp Z+L\sigma z\rceil$ and
$z^2/\log N\longrightarrow\infty$, then for some $B_L,c_L>0$,
\begin{equation}\label{pfa:tail-lower}
 e^{-B_Lz^2}\le\PFprob(Z>k_+)
 \le C_L e^{-c_Lz^2},\qquad
 \PFprob(Z>k_+)\ge
 c_L\frac{\sigma}{1+z}p_Z(k_+).
\end{equation}
\end{lemma}
\begin{proof}
Put $\psi(\theta)=\log\PFexp e^{\theta Z}$. A uniform coordinate of
width $w\le2u$ has tilted point probabilities between
$e^{-w|\theta|}$ and $e^{w|\theta|}$ times its original probabilities.
The identity $\Var U=\tfrac12\PFexp(U-U')^2$, with $U'$ an
independent copy, therefore bounds its tilted variance between
$e^{-2w|\theta|}\Var U$ and $e^{2w|\theta|}\Var U$.
For fixed $A$, the condition $z=o(\sqrt N)$ gives
$2uAz/\sigma=o(1)$, so
$c\sigma^2\le\psi''(\theta)\le C\sigma^2$ uniformly on
$|\theta|\le Az/\sigma$. Choose $A=A_L$ so that $cA>L$.
Integrating this lower bound shows that $\psi'$ at the two endpoints
brackets every $k$ in the stated window. Its strict monotonicity gives
the mean-setting tilt and \eqref{pfa:theta}. Since
$I'(x)=\theta_x$, integration from $\PFexp Z$ proves the bounds on $I$.

Each tilted uniform is discrete log-concave, and convolution preserves
this property \cite[Corollary 4.3]{ProbBMM}. At an integer mean $k$,
any such law $p$ satisfies
\begin{equation}\label{pfa:entropy-at-mean}
 p(k)\ge\{2\pi e(\PFvar(p)+1/12)\}^{-1/2}.
\end{equation}
Indeed, the piecewise linear interpolation of $\log p$ is concave,
so Jensen gives $\log p(k)\ge-H(p)$. Adding an independent uniform
variable on $[-1/2,1/2]$ gives differential entropy $H(p)$ and variance
$\PFvar(p)+1/12$; the Gaussian entropy upper bound proves
\eqref{pfa:entropy-at-mean}. The upper bound
$\max p\le2/\sqrt{1+4\PFvar(p)}$ is the discrete log-concave
maximal-atom bound \cite[Theorem 1.1]{ProbBMM}.
Undoing the tilt proves \eqref{pfa:tilt-density}.

The derivative bound on $I$ proves comparison over intervals of
length $c\sigma/(1+z)$. Sum over an interval immediately to the right
of $k_+$ to obtain the last inequality in \eqref{pfa:tail-lower} and
the lower exponential bound. Polynomial factors are absorbed using
$\log N=o(z^2)$. The upper bound is Hoeffding's inequality, since the
sum of squared uniform widths is $O(\sigma^2)$.
\end{proof}

\begin{lemma}[Growing finite differences, relative to the density]
\label{pfa:relative-difference}
Suppose $r<m$, $2m\le u$, $m=o(N)$, $m^3=o(\sigma^2)$, and
$zm/\sigma=o(1)$. For $W_\nu$ in \eqref{pfa:W-law}, uniformly on the
window of Lemma~\ref{pfa:tilt},
\begin{equation}\label{pfa:difference}
 \frac{|\nabla^{r-1}p_{W_\nu}(k)|}{p_Z(k)}
 \le C_L\sqrt r
       \left(\frac{C_L(\sqrt r+z)}{\sigma}\right)^{r-1}.
\end{equation}
The constant $C_L$ depends only on $L$.
\end{lemma}
\begin{proof}
In the extraction of Lemma~\ref{pfa:cycle-factor}, each altered
factor has length at most $s\le2r$, and there are at most $r$ of them.
Discarding those factors loses $O(r^3)$ variance. The untouched ordinary
uniform factors retain total variance $V\asymp\sigma^2$, also under the mean-setting tilt
of $Z$. Their largest individual variance $A$ is $O(u^2)$, so
$rA/V=O(r/N)=o(1)$.
For sufficiently large $N$, $A\le V/(2r)$. Accumulate factors until
their variance first reaches $V/(2r)$, and repeat $r$ times.
Each group has variance between $V/(2r)$ and $V/r$;
after fewer than $r$ groups, at least $V/r$ remains available.
Unused factors form a positive convolution kernel.

Every tilted group law is log-concave and has maximal mass at most
$C\sqrt r/\sigma$. For a unimodal probability mass function $p$,
$\|\nabla p\|_1=2\max p$. Distribute finite differences among distinct
groups and retain one group in supremum norm. Positive convolution
by the leftover factors cannot increase either norm. Thus, for
$0\le j\le r-1$, the tilted $W_\nu$ law satisfies
$\|\nabla^j p_{W_\nu,\theta}\|_\infty\le(C\sqrt r/\sigma)^{j+1}$.
This step uses only positivity of the remaining dilated factors,
not log-concavity.

Write $M_W(\theta)=\PFexp e^{\theta W_\nu}$ and
$M_Z(\theta)=\PFexp e^{\theta Z}$, and let $Sf(k)=f(k-1)$.
Undoing the tilt at $\theta=\theta_k$ gives
\[
 \frac{\nabla^{r-1}p_{W_\nu}(k)}{p_Z(k)}
 =\frac{M_W(\theta)}{M_Z(\theta)}
   \frac{(I-e^\theta S)^{r-1}p_{W_\nu,\theta}(k)}
        {p_{Z,\theta}(k)}.
\]
The independent deleted summand in \eqref{pfa:W-law} lies in $[0,r]$,
so $M_W/M_Z\le e^{|\theta|r}=O(1)$.
Expand $I-e^\theta S=(I-S)+(1-e^\theta)S$ and apply the preceding
norm bounds. Since $p_{Z,\theta}(k)\ge c/\sigma$ by
\eqref{pfa:entropy-at-mean}, the quotient is at most
\[
 C\sqrt r\left(\frac{C\sqrt r}{\sigma}+C|\theta|\right)^{r-1}.
\]
The bound $|\theta|\le C_Lz/\sigma$ proves \eqref{pfa:difference}.
\end{proof}

\begin{proposition}[Summing the retained classes at the endpoint scale]
\label{pfa:retained}
Set
\begin{equation*}
 z=\varepsilon N^{1/6},\qquad
 p=\lceil z^2\rceil,\qquad m=\lceil\Gamma z^2\rceil,
\end{equation*}
with fixed $\Gamma\ge1$ and fixed $\varepsilon>0$. Suppose a nonnegative
reference function $J(k)$ satisfies
$J(k)\ge c_L\sigma p_Z(k)/(1+z)$
on a moderate window of multiplier $L$.
On the character event \eqref{pfa:good-characters}, the sum of the
absolute class corrections of indices $1\le r<m$, relative to $J(k)$,
is at most
\begin{equation}\label{pfa:geometric-correction}
 \sum_{r=1}^{m-1}\left(C_{\Gamma,L}\varepsilon^3\right)^r.
\end{equation}
The bound holds uniformly on the window for all sufficiently large $N$,
and the exceptional shape probability is at most $4\cdot16^{-p}$.
\end{proposition}
\begin{proof}
For these scales, $ps=O(N^{2/3})<N$, $s\le2m<N/2$, and $2m<u$
eventually. All hypotheses of Lemma~\ref{pfa:relative-difference}
hold: $m^3=O(N)=o(\sigma^2)$ and
$zm/\sigma=O(N^{-1/2})$.

Combine \eqref{pfa:cycle-CDF}, \eqref{pfa:base-count},
\eqref{pfa:good-characters}, and \eqref{pfa:difference}.
Keeping the centralizer in $|C_\nu|=(N)_s/z_\nu\le N^s/z_\nu$ gives
the relative bound
\[
 C_L^r N^{s/2-3r/2}p^{s/2}
       \frac{s^{s/2}}{z_\nu}(\sqrt r+z)^r.
\]
We used $v\sigma=N^{3/2}$; the factor
$\sqrt r(1+z)/(\sqrt r+z)$ is at most $2\sqrt r$ and is absorbed
in $C_L^r$. The factor $\exp(Cr^2/N)$ is uniformly bounded.
Set $h=r-s/2\ge0$. By Lemma~\ref{pfa:centralizer}, the bound becomes
\begin{equation*}
 \left(\frac{C_Lp(\sqrt r+z)}{\sqrt N}\right)^r
            \left(\frac{r}{Np}\right)^h.
\end{equation*}
Since $r\le m=O(\Gamma p)$, the last factor is at most one eventually.
Also $p=O(z^2)$ and $\sqrt r+z=O_\Gamma(z)$, so the first base is at most
$C_{\Gamma,L}z^3/\sqrt N=C_{\Gamma,L}\varepsilon^3$.
Absorb the at most $2^r$ types of index $r$ into the same constant
and sum. Lemma~\ref{pfa:moment} gives the exceptional probability.
\end{proof}

\subsubsection{Order of the constants}\label{pfa:constants}
The proof of Theorem~\ref{pfa:main} in Section~\ref{pfa:proof} fixes its constants in this order:
the endpoint multiplier $L=1$ and the constant $B$ in \eqref{pfa:delta}; then $\Omega$ for
\eqref{pfa:very-small-tails}, with $L_0$ and the window constants for close means; then $\Gamma$
with $\Gamma\log2>2B+10$; finally an absolute $\varepsilon>0$ so small that each geometric series
in \eqref{pfa:geometric-correction}, for both uses, has the required sum, which is possible because
the constants in these series depend only on $\Gamma,\Omega,L_0$. The close residual has an extra
$\log N$ in its exponent and absorbs every fixed $B_{\Omega,L_0}$.

With these fixed choices, all necessary growth conditions hold:
\[
 \begin{gathered}
 ps=O(N^{2/3})<N,\qquad m=O(N^{1/3})<u/2,\qquad m^2/N=o(1),\\
 m^3=O(N)=o(\sigma^2),\qquad zm/\sigma=o(1).
 \end{gathered}
\]
Both regimes have failure at most $Ce^{-cz^2}$, and
$z^2=\varepsilon^2N^{1/3}$. Absorb the fixed factor
$\varepsilon^2$ into $c$ to obtain Theorem~\ref{pfa:main}.

\subsection{Support tails}\label{pfa:support-estimates}
The tails in Theorem~\ref{pfa:support-tail} and Corollary~\ref{pfa:qt-support} are tails of sums of
independent uniform coordinates, so Hoeffding's inequality and tuple counting suffice.

\begin{proof}[Proof of Theorem~\ref{pfa:support-tail}]
The tensor description of $M_{a,b}$ gives $T_\lambda\le D_+$ for
every $\lambda$. Hence the negative-cutoff set
$E_\lambda=\{k:F_{T,\lambda}(k)<F_{S,\lambda}(k)\}$ lies below
$D_+$. If it is nonempty, its largest element $k_*$ satisfies
\[
 \PFprob(T_\lambda\in E_\lambda)
 \le F_{T,\lambda}(k_*)<F_{S,\lambda}(k_*)\le R_\lambda.
\]
Also $\PFprob(S_\lambda\in E_\lambda)\le R_\lambda$, and the
cumulative defect at any negative cutoff is at most $R_\lambda$.
These bounds prove \eqref{pfa:support-conditional}; the case
$E_\lambda=\emptyset$ is immediate. Averaging, Markov's inequality, and the two uniform bounds
in Theorems~\ref{pfa:main} and~\ref{pfa:repair-theorem} give
\eqref{pfa:support-minimum}--\eqref{pfa:support-quenched}.

For the explicit comparison, delete every source copy of $S^\lambda$
whose degree is below $D_+$, and delete the same number of arbitrary
homogeneous target copies. The remaining source degrees are at least
$D_+$, and the target degrees at most $D_+$. Matching within each
$\lambda$ therefore preserves the filtration. The common dimension loss
divided by $N!$ is $\PFexp R_\Lambda=\eta_{a,b}$.
\end{proof}

The generating function \eqref{pfa:pgf} gives
\begin{equation*}
 \eta_{a,b}=
 \frac{\displaystyle\sum_{j=0}^{D_+-1}[q^j]([b]_q!)^a[a]_q!}
 {(b!)^a a!}.
\end{equation*}
An empty sum is zero. For $N\ge2$, define
\begin{align*}
 \delta&=\PFexp Y-D_+
 =\frac{(a-2)b(b-1)-(2b-1)a(a-1)}4,\\
 Q_Y&=\frac{ab(b-1)(2b-1)+a(a-1)(2a-1)}6.
\end{align*}
Here $Q_Y$ sums the squared widths of the independent uniform variables
forming $Y$.

\begin{proposition}[Explicit scalar bounds]\label{pfa:support-scalar}
For $1\le a\le b$ and $N=ab\ge2$,
\begin{align}
 \eta_{a,b}&\le
 \exp\left(-\frac{2(\delta+1)_+^2}{Q_Y}\right),
 \label{pfa:support-hoeffding}\\
 \eta_{a,b}&\le
 \min\left\{1,\frac{\binom{D_++N-2}{N-1}}{(b!)^a a!}\right\}.
 \label{pfa:support-counting}
\end{align}
\end{proposition}
\begin{proof}
The strict cutoff is $Y\le D_+-1$. If $\delta+1>0$, Hoeffding's
inequality \cite{ProbHoeffding} gives
\eqref{pfa:support-hoeffding}; otherwise the bound is one.
There are exactly $a(b-1)+(a-1)=N-1$ nontrivial uniform coordinates.
Each point in their product sample space has probability
$1/((b!)^a a!)$. Dropping the upper coordinate bounds leaves
$\binom{D_++N-2}{N-1}$ nonnegative integer tuples whose sum is at
most $D_+-1$, proving \eqref{pfa:support-counting}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{pfa:support-rates}]
For $a\le b$, the inequality
$(a-1)(2a-1)\le2a^2\le3b^2-b$ gives $Q_Y\le Nb^2/3$.
For $a\ge3$, the normalized gap is
\[
 \frac{\delta}{Nb}
 =\frac14\left(1-\frac2a-\frac{2a-1-2/a}{b}
                         +\frac{a-1}{b^2}\right).
\]
Its derivative in $b\ge a$ is positive. At $b=6a$ it equals
$1/6-65/(144a)+11/(144a^2)$, which increases for $a\ge3$ and
takes the value $2/81$ at $a=3$. Thus $\delta\ge2Nb/81$ in the
stated range, and \eqref{pfa:support-hoeffding} gives
$2\delta^2/Q_Y\ge8N/2187$.

For the entropy estimate put $n=D_++N-2$ and $k=N-1$. The bounds
$\binom nk\le(en/k)^k$ and $j!\ge(j/e)^j$ imply
\[
 \frac{\binom nk}{(b!)^a a!}
 \le\left(\frac{e^2n}{bk}\right)^k\frac{e^{a+1}}{ba^a}
 \le\left(\frac{e^2n}{bk}\right)^k,
\]
where the last step uses $b\ge a\ge3>e$. Also
\[
 \frac{D_++N-2}{b(N-1)}
 \le\frac{2D_+}{bN}+\frac1b
 =\frac ab+\frac1a-\frac1{ab}.
\]
For the first inequality, clearing the positive denominators leaves
$D_+(N-2)+N\ge0$. The last two displays prove
\eqref{pfa:support-entropy-simple}. Since $a/b+1/a\le2/m_*$,
$\log\eta_{a,b}\le-(N-1)\log m_*+(N-1)\log(2e^2)$.
If $b\asymp a^2$, then $N\asymp a^3$ and
$\log m_*=(1/3)\log N+O(1)$, proving \eqref{pfa:support-square}.
\end{proof}

The restriction $a\ge3$ is necessary: for $a=2$, $\delta=1/2-b$ and
\eqref{pfa:support-hoeffding} gives no decay, while for $a=3$,
$\delta=(b^2-13b+6)/4$ and the strict-cutoff Hoeffding bound is less
than one precisely for integers $b\ge13$.

Nonnegative multiplicities make the support bound at $t=1$ valid in
each $t$-degree.
\begin{proof}[Proof of Corollary~\ref{pfa:qt-support}]
By \eqref{pfa:qt-specializations},
$\mathcal T^{(r)}(X;q,1)=H_b[H_a(X;q)^r]$ has $q$-degree at most
$D_r=rb c_a+c_b$. Since all bigraded Schur multiplicities are
nonnegative, each target $(\lambda,j)$ fiber has the same support
bound. Apply the proof of Theorem~\ref{pfa:support-tail} in that
fiber: both its conditional sign-failure mass and its cumulative
defect are bounded by its source probability of degree below $D_r$.
Averaging with $w$ gives the bound by $\eta_r$.

The independent-uniform representation of $Y_r$ has $M_r$ nontrivial
coordinates and $(b!)^{ra}a!$ equiprobable outcomes. Dropping the upper
coordinate bounds leaves $\binom{D_r+M_r-1}{M_r}$ nonnegative integer
tuples with sum at most $D_r-1$, proving the counting bound.
Write $M=M_r$. The binomial and factorial bounds give
\[
 \frac{\binom{D_r+M-1}{M}}{(b!)^{ra}a!}
 \le\left[\frac{e^2(D_r+M)}{bM}\right]^M
       \frac{e^{ra+1}}{b^{ra-a+1}a^a}.
\]
For $a\ge3$, the last factor is at most $(e/a)^{ra+1}\le1$.
Also $M\ge N/2$ and
$D_r=N(a-1)/2+b(b-1)/2\le(a-1)M+bM/(ra)$.
Thus $(D_r+M)/(bM)\le a/b+1/(ra)$, proving the entropy bound.

For the exponential bound, let $\delta_r=\PFexp Y_r-D_r$. Directly,
\[
 \frac{\delta_r}{Nb}
 =\frac{b-2a+1}{4b}
  -\frac{2b(b-1)-a(a-1)}{4rab^2}.
\]
This expression increases with $r\ge1$. The $r=1$ calculation in
Corollary~\ref{pfa:support-rates} therefore gives
$\delta_r\ge2Nb/81$ when $b\ge6a\ge18$.
The squared-width sum satisfies
$Q_{B,r}\le rQ_{B,1}\le Nb^2/3$. Hoeffding's inequality at the
strict cutoff $D_r-1$ yields
\[
 \eta_r\le\exp\left(-\frac{2(\delta_r+1)^2}{Q_{B,r}}\right)
          \le e^{-8N/2187}.
\]
Finally, if $b\asymp ra^2$ and $ra\to\infty$, then
$a/b+1/(ra)\asymp1/(ra)$ and $(N-M_r)\log(ra)=O(N)$.
The entropy bound gives $\log\eta_r\le-N\log(ra)+O(N)$.
At fixed $a$, $N=rab\asymp r^2a^3$, so
$\log(ra)=\tfrac12\log N+O(1)$.
\end{proof}

\section{Spectral realization and conditional moments}\label{app:variance-proofs}
Section~\ref{app:moments} uses the exact conditional means and variances of $T_\lambda$ and
$S_\lambda$, and its width and height families need variances of order $b^3$ uniformly in the
shape. Expanding the plethysms gives neither. Instead, a Hermitian element of the group algebra
realizes each grading on the irreducible spaces, and conjugation averages turn its moments into
character values, which can be bounded uniformly.

\subsection{Operators on irreducible spaces}\label{sec:operators}
The fake-degree polynomial of $S^\nu$ in $R_n$ is
$f^\nu(q)=\sum_{T\in\SYT(\nu)}q^{\maj(T)}$.
In a unitary Wedderburn decomposition of $\C[S_n]$, choose a
Hermitian element $Z_n\in\C[S_n]$ whose matrix on $S^\nu$ is diagonal
in the Young basis with entries $\maj(T)$. It exists because
$\C[S_n]\cong\bigoplus_\nu\End(S^\nu)$. Right multiplication by $Z_n$ on the regular
module has graded Frobenius character $H_n$, and $0\le Z_n\le c_nI$
in every unitary representation.

Embed identical copies of $Z_a$ in the $b$ blocks, and embed $Z_b$ in the
subgroup permuting whole blocks. Put
\begin{equation}\label{eq:A}
 A_{a,b}=K_{a,b}+L_{a,b},\qquad
 K_{a,b}=\sum_{j=1}^bZ_a^{(j)},\quad L_{a,b}=Z_b^{\mathrm{blocks}}.
\end{equation}
The inner sum is invariant under block permutations, so $K_{a,b}$ and
$L_{a,b}$ commute.

\begin{proposition}[Spectral realization]\label{prop:spectral}
For every $\lambda\vdash N$,
\begin{equation}\label{eq:spectral}
 u_\lambda(q)=\Tr_{S^\lambda}q^{A_{a,b}},\qquad
 v_\lambda(q)=\Tr_{S^\lambda}q^{A_{b,a}}.
\end{equation}
Thus $T_\lambda,S_\lambda$ are normalized eigenvalue distributions of
explicit Hermitian elements on the same irreducible space.
\end{proposition}
\begin{proof}
Use the same graded left-module isomorphism $R_a\cong\C[S_a]$ in every
factor, and $R_b\cong\C[S_b]$. The resulting tensor identification with
$\C[W_{a,b}]$ respects outer permutations. Right multiplication by the
sum of the inner $Z_a$'s acts independently of the outer coordinate,
because that sum is invariant under its permutations. Right multiplication
by the outer $Z_b$ changes only the outer coordinate. Hence their sum gives
the product grading in \eqref{eq:modules}. Induction identifies it with
right multiplication by $A_{a,b}$ on $\C[S_N]$.
In the bimodule decomposition of the regular representation, the left
$S^\lambda$-multiplicity space is its dual. The right action on that dual
has the same eigenvalue multiset as the chosen Hermitian matrix,
proving \eqref{eq:spectral}.
\end{proof}

\subsection{Classical fixed-shape moments and conditional means}\label{prob:mean-derivation}
Conjugation averaging reduces the conditional means to the mean and variance of the major index on
a random tableau, which are classical.
Let $\operatorname{ct}(\nu)=\sum_{(i,j)\in\nu}(j-i)$ be the content
sum of $\nu\vdash n$, put $v_n=n(n-1)(2n+5)/72$, and let $\E_\nu$ and
$\Var_\nu$ refer to a uniformly random standard Young tableau of shape
$\nu$. The hook formula gives
\begin{equation}\label{eq:majmoments}
 \E_\nu\maj=\frac{c_n-\operatorname{ct}(\nu)}{2},\qquad
 \Var_\nu\maj=\frac1{12}\left(\sum_{j=1}^n j^2-
                  \sum_{c\in\nu}h_c^2\right)\le v_n.
\end{equation}
These moment identities are due to Adin--Roichman
\citep[Propositions~3.1--3.2]{AR}. They follow by taking
first and second cumulant derivatives of
$q^{n(\nu)}[n]_q!/\prod_{c\in\nu}[h_c]_q$ at $q=1$.
The last bound uses $\sum_ch_c^2\ge n$.
Averaging $Z_n$ over conjugation by $S_n$ (twirling) therefore gives
\begin{equation}\label{eq:twirlZ}
 \mathsf E_nZ_n=\frac12\left(c_nI-\sum_{i<j}(ij)\right).
\end{equation}
The normalized squared trace of $Z_n-\mathsf E_nZ_n$ on each irreducible
is at most $v_n$.

\begin{proof}[Proof of Proposition~\ref{prop:means}]
Twirling preserves normalized traces, so apply \eqref{eq:twirlZ} to
the inner and outer groups. An inner
transposition has cycle type $2$, and a transposition of two blocks has
cycle type $2^a$.
The content eigenvalue of the transposition class sum gives
\eqref{eq:contentratio}.
\end{proof}

\subsection{Exact inner, outer, and mixed moments}\label{sec:variance}
To compute the variance of $A_{n,m}=K_{n,m}+L_{n,m}$ on $S^\lambda$,
we must retain the conditional covariance of the inner and outer parts.
Conjugation averages that preserve a block swap reduce this covariance
to the two cycle types of its product with an inner transposition.
Write $\tau_\lambda=d_\lambda^{-1}\Tr_{S^\lambda}$, and
$\Var_\lambda$ for the variance with respect to $\tau_\lambda$.
\begin{theorem}[Exact conditional variances]\label{thm:exactvariance}
Let $n,m\ge2$, $N=nm$, and fix $\lambda\vdash N$. Write $r=r_\lambda$,
take $c_j$ from the conventions and $v_j$ from \eqref{eq:majmoments},
and put
\[
\alpha_j=\frac43\binom j3,
\qquad \beta_j=\frac32\binom j4,
\qquad x=r(2),\quad y=r(2^n).
\]
Let $K=K_{n,m}$ and $L=L_{n,m}$ be as in \eqref{eq:A}, with identical
copies of $Z_n$ on the $m$ blocks, and put $V_K=\Var_\lambda K$,
$V_L=\Var_\lambda L$, and
$C_{KL}=\tau_\lambda(KL)-\tau_\lambda(K)\tau_\lambda(L)$. Then
\[
\begin{aligned}
V_K={}&m v_n+m\alpha_n r(3)
 +\left(m\beta_n+\frac{m(m-1)c_n^2}{4}\right)r(2^2)
 -\frac{m^2c_n^2}{4}x^2,\\
V_L={}&v_m+\alpha_m r(3^n)+\beta_m r(2^{2n})
 -\frac{c_m^2}{4}y^2,\\
C_{KL}={}&\frac{c_nc_m}{4}
 \left((m-2)r(2^{n+1})+2r(4,2^{n-2})-mxy\right),\\
\sigma^2_{n,m}(\lambda):={}&\operatorname{Var}_{\lambda}A_{n,m}
 =V_K+V_L+2C_{KL}.
\end{aligned}
\]

A term whose combinatorial coefficient is zero is omitted. In particular,
there is no need to evaluate $r(3^n)$ when $m=2$, or $r(2^{2n})$
when $m<4$. All other displayed cycle types fit in $S_N$. The formulas
are independent of the choices of Young bases used to define the $Z_j$.

\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:exactvariance}]
Write $\mathsf E_j$ for conjugation averaging over $S_j$. In the
central element $\mathsf E_jZ_j^2$, the graded regular character gives
the coefficient of a permutation $g$ as
\[
\frac1{j!}\left.(q\partial_q)^2\kappa_j(g;q)\right|_{q=1}.
\]

Indeed, the regular-module realization of $Z_j$ gives
\[
\kappa_j(g;q)=\sum_{h\in S_j}[h^{-1}g^{-1}h]q^{Z_j}
=j![g^{-1}]\mathsf E_jq^{Z_j}.
\]

Differentiating twice proves the coefficient identity. The inverse has
the same cycle type, and the conjugation average depends only on the
major-index eigenvalue multiset on each irreducible, not on its basis.

Put $Q_j(q)=[j]_q!$. Since
\[
\kappa_j(\rho;q)
=Q_j(q)\frac{(1-q)^{j-\ell(\rho)}}{\prod_{s\in\rho}[s]_q},
\]
a permutation with $j-\ell(\rho)>2$ contributes zero to this
derivative.
For cycle types $1^j$, $2,1^{j-2}$, $3,1^{j-3}$, and
$2^2,1^{j-4}$, the second Euler derivatives over $j!$ are
$c_j^2/4+v_j$, $-c_j/2$, $2/3$, and $1/2$, respectively.

For the identity, $Q_j/j!$ is the probability generating function of
a sum of independent uniforms on $\{0,\ldots,i-1\}$, $1\le i\le j$.
Their means sum to $c_j/2$ and their variances sum to $v_j$.
For a transposition, differentiate
$Q_j(q)(1-q)/(1+q)$. For the last two classes differentiate
$Q_j(q)(1-q)^2/[3]_q$ and $Q_j(q)(1-q)^2/[2]_q^2$.

Thus, with $C_\rho$ denoting the sum of all permutations of the indicated
nontrivial cycle type in $S_j$,
\[
\mathsf E_jZ_j=\frac12(c_jI-C_2),
\]
\[
\mathsf E_jZ_j^2
=\left(\frac{c_j^2}{4}+v_j\right)I
-\frac{c_j}{2}C_2+\frac23C_3+\frac12C_{2^2}.
\]

There are $c_j$ transpositions, $2\binom j3$ three-cycles, and
$3\binom j4$ double transpositions. Taking normalized traces gives
\[
\tau(Z_n^2)=\frac{c_n^2}{4}+v_n-\frac{c_n^2}{2}x
+\alpha_n r(3)+\beta_n r(2^2).
\]

Independent averaging over distinct inner blocks $i,j$, whose supports
are disjoint, gives
\[
\tau(Z_n^{(i)}Z_n^{(j)})
=\frac{c_n^2}{4}\bigl(1-2x+r(2^2)\bigr).
\]

Summing the $m$ diagonal terms and $m(m-1)$ ordered off-diagonal terms,
then subtracting
$\tau(K)^2=m^2c_n^2(1-x)^2/4$, proves the formula for $V_K$.
Applying the same one-block second-moment identity to the outer $S_m$
multiplies each cycle length by $n$, proving the formula for $V_L$.

For the covariance, $K$ is invariant under the block permutation group.
Consequently $\tau(KL)=\tau(K\mathsf E_mL)$. Let $B_{uv}$ exchange
blocks $u,v$. To average $Z_n^{(i)}$ while preserving $B_{uv}$, use
arbitrary conjugation in block
$i$ if $i\notin\{u,v\}$, and simultaneous identical conjugation in
blocks $u,v$ otherwise. An inner transposition multiplied by $B_{uv}$
has cycle type
\[
2^{n+1}\quad(i\notin\{u,v\}),\qquad
(4,2^{n-2})\quad(i\in\{u,v\}).
\]

It follows that
\[
\tau(KB_{uv})
=\frac{mc_n}{2}y
-\frac{c_n}{2}\bigl((m-2)r(2^{n+1})+2r(4,2^{n-2})\bigr).
\]

Use $\mathsf E_mL=(c_mI-\sum_{u<v}B_{uv})/2$, sum over the $c_m$
block swaps, and subtract
$\tau(K)\tau(L)=mc_nc_m(1-x)(1-y)/4$ to obtain $C_{KL}$.
All reductions used conjugation averages and cycle types, establishing
the stated independence from the bases.

\end{proof}

\subsection{Uniform bounds}
For fixed $a$, the operator ranges give only $O(b^4)$ variance bounds.
Twirling and approximate factorization of normalized characters on
disjoint supports reduce this to $O(b^3)$, uniformly over all shapes,
as needed in Section~\ref{app:moments}.

\begin{lemma}[Disjoint-support factorization]\label{lem:charcov}
Suppose $g,h$ move $u,v$ points and their disjoint union fits in
$S_N$. Then, for every irreducible normalized character,
\begin{equation}\label{eq:charcov}
 |r(g\sqcup h)-r(g)r(h)|\le\frac{2uv}{N}.
\end{equation}
Consequently, for $j\le N/2$,
\begin{equation}\label{eq:transpower}
 |r_j-x^j|\le\frac{4j(j-1)}{N}.
\end{equation}
\end{lemma}
\begin{proof}
Average $h$ over all conjugates. By Schur's lemma, its average matrix
is $r(h)I$. A random conjugate has support meeting that of $g$
with probability at most $uv/N$, by the union bound. Off that event the
product has the fixed disjoint-union class. Normalized characters have
absolute value at most one, proving \eqref{eq:charcov}.
Apply the estimate successively to $j-1$ disjoint transpositions and one
further transposition. The errors sum to
$\sum_{h=1}^{j-1}8h/N=4j(j-1)/N$.
\end{proof}

For inner size $n$ and outer count $m$, define
\begin{align*}
 I(n,m)&=m\left(v_n+\frac{c_n(2n-3)}4+\frac{2c_n^2}{n}\right),\\
 O(n,m)&=v_m+\frac{c_m(2m-3)}4+\frac{2nc_m^2}{m}.
\end{align*}

\begin{theorem}[A conditional variance bound without a shape cutoff]\label{thm:variance}
For $n,m\ge2$, in every irreducible representation of $S_{nm}$,
\begin{equation}\label{eq:mastervariance}
 \Var A_{n,m}\le
 \left(\sqrt{I(n,m)}+
 \min\left\{\sqrt{O(n,m)},\frac{c_m}{2}\right\}\right)^2.
\end{equation}
In particular, for $b\ge a\ge2$,
\begin{equation}\label{eq:coarsevariance}
 \Var T_\lambda,\Var S_\lambda\le4a^3b^3.
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:variance}]
Work in a fixed irreducible representation with its normalized trace.
Twirling is orthogonal projection for the Hilbert--Schmidt
inner product.

Independent twirling over the $m$ inner groups sends
$K=\sum_{j=1}^m Z_n^{(j)}$ to
$K_0=\tfrac12(mc_nI-C_E)$,
where $C_E$ is the sum of transpositions in the $m$ disjoint complete
graphs on $n$ vertices. Write $Z_n^{(j)}=\bar Z_j+D_j$, where $\bar Z_j$
is the twirl of $Z_n^{(j)}$ and the twirl of $D_j$ is zero. Independent twirling makes all cross terms $D_iD_j$, $i\ne j$,
vanish in trace. Equation~\eqref{eq:majmoments} bounds the remaining
squared traces by $mv_n$. Orthogonality to the twirled part gives
$\Var K\le mv_n+\tfrac14\Var C_E$.
There are $e=mc_n$ edges, $o=mn(n-1)(n-2)$ ordered pairs of distinct
edges sharing one endpoint, and $d=e(e-1)-o$ disjoint ordered pairs.
Consequently
\begin{equation*}
 \Var C_E=e(1-x^2)+o\bigl(r(3)-x^2\bigr)
                       +d\bigl(r(2^2)-x^2\bigr).
\end{equation*}
The first two parentheses are at most one. The third is at most $8/(nm)$
by Lemma~\ref{lem:charcov}. Thus
\[
 \Var C_E\le e+o+\frac{8e^2}{nm}
 =mc_n(2n-3)+\frac{8mc_n^2}{n},
 \qquad\text{so}\qquad \Var K\le I(n,m).
\]

For the outer operator $L=Z_m^{\mathrm{blocks}}$, twirl over the block group.
Its noncentral squared trace is at most $v_m$. Its central part is
$(c_mI-C_B)/2$, where $C_B$ sums all swaps of two blocks. There are
$e=c_m$ swaps and $o=m(m-1)(m-2)$ ordered overlapping pairs. Disjoint swaps
move $2n$ points each, so their normalized-character covariance is at most
$8n^2/(nm)=8n/m$. Therefore
\begin{equation*}
 \Var L\le v_m+\frac14\left\{c_m(2m-3)+\frac{8n c_m^2}{m}\right\}
 =O(n,m).
\end{equation*}
If $m<4$ there are no disjoint pairs, and the same upper bound follows by
retaining the positive extra term. The range $0\le L\le c_mI$ also gives $\Var L\le c_m^2/4$.
The triangle inequality for the centered Hilbert--Schmidt norm proves
\eqref{eq:mastervariance}.

For the coarse estimate, $v_n\le n^3/24$ and $c_n\le n^2/2$ imply
$I(n,m)\le mn^3$ and $O(n,m)\le nm^3$. Hence
$\Var A_{n,m}\le2mn^3+2nm^3$. Applying this bound to $(n,m)=(a,b)$
and $(b,a)$ gives \eqref{eq:coarsevariance}.

\end{proof}

\section{Support calculations and explicit shape families}\label{app:shape-examples}
The thresholds and intervals stated in Section~\ref{app:moments} come with explicit constants, and
those constants come from bounding the two margins in the support--moment criterion by hand on each
shape family, which is what this appendix does.

\subsection{Support bounds}\label{prob:support-calculations}
The lower bounds and the first upper bounds come from the plethystic
alphabet and coinvariant reciprocity; fusion and a one-letter expansion
then give the sharper upper bounds of Corollary~\ref{cor:depth-support}.
\begin{proof}[Proof of Theorem~\ref{thm:support}]
Consider $Q_{a,b}=H_a[H_b]$. Since the outer coinvariant degrees are
nonnegative, no constituent occurs earlier than in $H_b^a$: indeed,
$H_a[H_b]=\sum_\nu f^\nu(q)s_\nu[H_b]$, whereas $H_b^a$ contains every
$s_\nu[H_b]$ with positive multiplicity in degree shift zero.
Here $f^\nu(q)$ is the fake-degree polynomial of
Section~\ref{sec:operators}.

Replacing $H_b$ by $h_b[X/(1-q)]=H_b/(q;q)_b$ introduces only additional
nonnegative shifts. The product $h_b[X/(1-q)]^a$ is a multidegree piece
of $\Sym(V\otimes\C^a\otimes\C[z])$. By the Cauchy identity, the
earliest possible
$S^\lambda V$ occurs at the minimum degree of
$s_\lambda[1^a/(1-q)]$. The ordered alphabet has $a$ letters in degree
zero, $a$ in degree one, and so on. Column strictness forces an entry in
row $i$ to be at least the $i$-th letter. Filling each row with that letter
attains $\eta_a(\lambda)$, proving the lower source bound.
Interchange $a,b$ for the target.

Coinvariant reciprocity is $q^{c_n}H_n(q^{-1})=\omega H_n$, where
$\omega$ is the involution sending $s_\lambda$ to $s_{\lambda'}$.
For a homogeneous inner character $g$ of symmetric-function degree $a$,
the power-sum signs give
$(\omega f)[\omega g]=\omega[(\omega^{a+1}f)[g]]$.
Applying these identities to both layers gives
\begin{equation*}
 q^{D_+}P_{a,b}(q^{-1})
 =\omega\left[(\omega^{a+1}H_b)[H_a]\right].
\end{equation*}
The outer character $\omega^{a+1}H_b$ still has nonnegative degrees, so
the lower-bound argument applied to its $\lambda'$-coefficient gives the
target upper bound; interchanging $a,b$ gives the other one.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:depth-support}]
The fusion theorem \citep[Theorem~1.2]{foulkesI} makes both
$(P_{a,b}-H_N)/(1-q)$ and $(Q_{a,b}-H_N)/(1-q)$ Schur positive.
Thus the cumulative functions of $T_\lambda,S_\lambda$ dominate
that of the normalized fake-degree polynomial $[s_\lambda]H_N/d_\lambda$.
By the $q$-hook formula, or coinvariant reciprocity, its largest degree
is $c_N-n(\lambda')$, which also bounds both conditional supports.

For the depth bound, put $H_0=1$; the one-letter expansion is
\[
 H_n[x+Y]=\sum_{j=0}^n
       \qbin nj x^{n-j}H_j[Y].
\]
It follows by expanding $h_n[(x+Y)/(1-q)]$ and using
$h_i[x/(1-q)]=x^i/(q;q)_i$. The coefficient of $Y$-degree $j$
has $q$-degree at most
$j(n-j)+c_j\le j(n-1)$.
Write $H_a[x+Y]=x^a+Z$. Every term of $Z$ has positive $Y$-degree,
and its part of $Y$-degree $j$ has $q$-degree at most $j(a-1)$.
Expanding the outer factor gives
\[
 H_b[x^a+Z]=\sum_{m=0}^b
       \qbin bm x^{a(b-m)}H_m[Z].
\]
Only $m\le r$ contributes to $Y$-degree $r$.
In $H_m[Z]$, the outer grading contributes at most $c_m$,
and the inner grading at most $r(a-1)$: every Adams operation
multiplies the inner $q$-degree and $Y$-degree by the same integer.
Including the Gaussian factor bounds the total $q$-degree by
$m(b-m)+c_m+r(a-1)\le r(a+b-2)$.
If $\lambda=(N-r,\nu)$, then $s_\lambda[x+Y]$ contains
$x^{N-r}s_\nu[Y]$ with coefficient one. Schur positivity and
branching therefore transfer this bound to $[s_\lambda]P_{a,b}$.
Interchanging $a,b$ gives it for $Q_{a,b}$.
When $r\le a\le b$, maximizing
$mb-m(m+1)/2$ over $m\le r$ gives
$r(a+b-2)-c_r$ in both orientations.
Once both cumulative functions reach one their difference is zero,
proving the cutoff assertion.
\end{proof}

\begin{lemma}[Shape estimates]\label{lem:shape}
Let $\lambda\vdash N$.
\begin{enumerate}
\item If $\lambda_1\le w$, then
\[
 \eta_m(\lambda)\ge\frac{N^2}{2mw}-\frac N2,
 \qquad
 x_\lambda\le\frac{w-N/w}{N-1}.
\]
\item If $\ell(\lambda)\ge l$, then
\[
 \eta_m(\lambda)\ge\sum_{i=0}^{l-1}\lfloor i/m\rfloor,
 \qquad
 x_\lambda\le1-\frac{2(l-1)}{N-1}.
\]
\item For all $\lambda$,
\[
 \frac{n(\lambda)}m-\frac{(m-1)N}{m}
 \le\eta_m(\lambda)\le\frac{n(\lambda)}m.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Under a width cap, each level of $m$ consecutive rows, which share one
weight in \eqref{eq:eta}, holds at most $mw$ boxes. Filling the levels
in increasing order minimizes $\eta_m(\lambda)$ under these capacities,
so $\eta_m(\lambda)\ge N^2/(2mw)-N/2$. Indeed, if $N=mwr+s$ with
$0\le s<mw$, the exact minimum under the capacities is
$mw\,r(r-1)/2+rs$, which exceeds that bound by $s(mw-s)/(2mw)$. Also
$\sum_i\lambda_i^2\le wN$ and $\sum_j(\lambda_j')^2\ge N^2/w$;
substitute in \eqref{eq:contentratio}.
The height lower bound follows by placing one box in each row.
Among partitions of height at least $l$, the hook $(N-l+1,1^{l-1})$
maximizes the content sum, because moving a box to a higher row
increases that sum and the hook dominates all such partitions. Its transposition ratio is
$1-2(l-1)/(N-1)$. The last pair of inequalities follows from
$(i-1)/m-(m-1)/m\le\lfloor(i-1)/m\rfloor\le(i-1)/m$.
\end{proof}

\subsection{Width and height thresholds}\label{prob:width-proof}
Both families satisfy the support--moment criterion \eqref{eq:intervaltest}
once $b$ is large; the two proofs differ only in how they bound the
margins.
\begin{proof}[Proof of Theorem~\ref{thm:width}]
Let $\gamma=N^{-2}\sum_j(\lambda_j')^2\in[1/w,1]$.
The content formula gives
\begin{equation}\label{eq:xgamma}
 0\le x_\lambda+\gamma
 =\frac{2n(\lambda')+N(1-\gamma)}{N(N-1)}
 \le\frac{w}{N-1}.
\end{equation}
Since $|x|,\gamma\le1$, Lemma~\ref{lem:charcov} implies
$|r_a-(-\gamma)^a|\le(4(a-1)+2w)/b$.
Define
\[
 t(\gamma)=\frac{1-(-\gamma)^a}{4},\qquad
 s(\gamma)=\frac{a(1+\gamma)}4.
\]
The exact means give
\begin{align*}
 \mu_T&\le t(\gamma)b^2+(c_a+a-1+w/2)b,\\
 \mu_S&\ge s(\gamma)b^2-\frac{a+w}{2}b.
\end{align*}
The second inequality uses $r_b\le1$ and \eqref{eq:xgamma}.
Since $2n(\lambda)=N^2\gamma-N$, Lemma~\ref{lem:shape} gives
\[
 L_\lambda\ge\frac{a\gamma}{2}b^2-(a-\tfrac12)b,
 \qquad U_\lambda\le\frac12b^2+(c_a-\tfrac12)b.
\]
Therefore
\begin{align*}
 L_\lambda-\mu_T
 &\ge\frac{2a\gamma-1+(-\gamma)^a}{4}b^2
 -(c_a+2a+w+1)b,\\
 \mu_S-U_\lambda
 &\ge\frac{a(1+\gamma)-2}{4}b^2
 -(c_a+a+w+1)b.
\end{align*}
The leading-coefficient functions are increasing on $[0,1]$.
Under \eqref{eq:explicitB}, the two gaps are at least $gb^2/2$ and
$hb^2/2$.
If $L_\lambda\ge U_\lambda$, use support separation. Otherwise each
endpoint product in \eqref{eq:intervaltest} is at least $ghb^4/4$, and
Theorem~\ref{thm:variance} bounds $\sigma_T\sigma_S$ by $4a^3b^3$, so
the last requirement in \eqref{eq:explicitB} proves the result.

For odd $a$ and $w\le2a-1$,
$2a/w-1-w^{-a}\ge w^{-1}-w^{-a}>0$ when $w>1$; at $w=1$ it is
$2a-2>0$. For even $a$, the boundary $w=2a$ has $4g=(2a)^{-a}>0$.
The second coefficient $h$ is positive in all these cases.
\end{proof}

Lemma~\ref{lem:shape} bounds the source support and mean in terms of
height, without restricting width.
\begin{proof}[Proof of Corollary~\ref{cor:height}]
Put $l=\lceil hb\rceil$ and suppose $\ell(\lambda)\ge l$.
Lemma~\ref{lem:shape} gives
\[
 L_\lambda\ge\frac{l(l-1)}{2a}-\frac{(a-1)l}{a}
              =\frac{h^2}{2a}b^2-O_{a,h}(b).
\]
If $a$ is even, \eqref{eq:transpower} gives
$r_a\ge x_\lambda^a-4(a-1)/b\ge-4(a-1)/b$.
The target mean therefore satisfies
$\mu_T\le b^2/4+O_a(b)$.
For odd $a$, the bound $r_a\ge-1$ instead gives
$\mu_T\le b^2/2+O_a(b)$.
For the source mean, $r_b\le1$ and the height estimate for $x_\lambda$
give
\[
 \mu_S\ge\frac{ab(b-1)(l-1)}{2(ab-1)}
          \ge\frac h2b^2-O_{a,h}(b).
\]
Also $U_\lambda\le D_+=b^2/2+O_a(b)$. Thus
$\mu_S-U_\lambda\ge\tfrac{h-1}{2}b^2-O_{a,h}(b)$,
while the leading coefficient of $L_\lambda-\mu_T$ is at least
$h^2/(2a)-1/4$ for even $a$ and $h^2/(2a)-1/2$ for odd $a$.
Both gaps are positive of order $b^2$ under the stated hypotheses.
If $L_\lambda\ge U_\lambda$, use support separation. Otherwise
each endpoint product in \eqref{eq:intervaltest} is at least
$(L_\lambda-\mu_T)(\mu_S-U_\lambda)$, of order $b^4$ uniformly
over the shapes. Since $\sigma_T\sigma_S\le4a^3b^3$,
Theorem~\ref{thm:interval} applies for all sufficiently large $b$.
\end{proof}

The same argument can use the column sizes directly. For fixed $a$,
let $\lambda_b\vdash ab$ and
$\gamma_b=(ab)^{-2}\sum_j(\lambda_b')_j^2$.
The shape and mean bounds give
\[
 \frac{L_{\lambda_b}-\mu_T}{b^2}
 \ge\frac{2a\gamma_b-1+x_{\lambda_b}^a}{4}-O_a(b^{-1}),
 \qquad
 \frac{\mu_S-U_{\lambda_b}}{b^2}
 \ge\frac{a(1-x_{\lambda_b})-2}{4}-O_a(b^{-1}).
\]
Consequently, positive lower limits of both displayed leading terms
suffice for complete positivity, without a width or height cutoff.

\subsection{Sixth-power families}\label{sec:explicit}
At $a=6$ the uniform variance bound of Theorem~\ref{thm:variance} is too crude for the thresholds
in Theorem~\ref{thm:explicit}, so we first sharpen it.
\begin{corollary}[Variance bounds for the sixth power]\label{prob:sixth-variance}
For $a=6$, the sharper bounds
\begin{align}
 \sqrt{\Var T_\lambda}
 &\le B_T(b):=\sqrt{\frac{695}{6}b}+\sqrt{\frac{59}{18}b^3},\label{eq:BT}\\
 \sqrt{\Var S_\lambda}
 &\le B_S(b):=\sqrt{\frac{14}{3}b^3}+\frac{15}{2}\label{eq:BS}
\end{align}
hold for every $\lambda\vdash6b$. For $b\ge32$, each variance is at most $5b^3$.
\end{corollary}
\begin{proof}
For $n=6$, direct simplification gives
$I(6,b)=\frac{695}{6}b$, $O(6,b)\le\frac{59}{18}b^3$,
and $I(b,6)\le(14/3)b^3$. Use the range bound $c_6/2=15/2$ for the
source outer term. Then \eqref{eq:mastervariance} gives
\eqref{eq:BT}--\eqref{eq:BS}.
For $b\ge32$,
$B_T(b)/b^{3/2}<11/32+11/6=209/96<\sqrt5$, while
$B_S(b)/b^{3/2}<13/6+1/24=53/24<\sqrt5$.
The inequality $15/(2b^{3/2})<1/24$ follows from $32^3>180^2$.
\end{proof}

For $a=6$, define $M_b=(b^2+79b-20)/4$ and $U_b=(b^2+29b)/2$.
The exact means and \eqref{eq:transpower} imply
$\mu_T\le M_b$ and $T_\lambda\le U_b$.
Indeed $r_6\ge x^6-20/b\ge-20/b$ and $1-x\le2$. With
Corollary~\ref{prob:sixth-variance}, these bounds give smaller thresholds
than \eqref{eq:explicitB}.

\begin{theorem}[The explicit ranges]\label{thm:explicit}
For $\lambda\vdash6b$, each condition below implies
$[s_\lambda]F_{6,b}\in\N[q]$:
\[
\begin{array}{c|c}
\text{shape condition}&\text{sufficient range}\\\hline
\lambda_1\le6&b\ge120\\
\lambda_1\le11&b\ge1200\\
\ell(\lambda)\ge2b+1&b\ge350\\
\ell(\lambda)\ge\lceil7b/4\rceil&b\ge10240.
\end{array}
\]
\end{theorem}
\begin{proof}
For width at most $w$, Lemma~\ref{lem:shape} gives
$S_\lambda\ge L_b:=3b^2/w-3b$.
When $6b\ge w^2$, the same lemma gives $x\le0$, so
$\mu_S\ge m_b:=3b(b-1)/2$.
For an overlapping support interval, the endpoint products in
Theorem~\ref{thm:interval} are at least
$(L_b-M_b)(m_b-L_b)$ and $(U_b-M_b)(m_b-U_b)$.

If $w=6$ and $b\ge120$, then $L_b-M_b=(b^2-91b+20)/4\ge29b/4$ and $m_b-L_b=b^2+3b/2$, whose
product exceeds $5b^3$. Also $U_b-M_b\ge b^2/8$ and
$m_b-U_b\ge b^2/2$, so the other product is at least $b^4/16>5b^3$.

If $w=11$ and $b\ge1200$, then $L_b-M_b=(b^2-1001b+220)/44\ge199b/44$ and
$m_b-L_b\ge27b^2/22$, whose product is at least $(5373/968)b^3>5b^3$. The same upper-endpoint
estimate applies. The support--moment theorem and \eqref{eq:BT}--\eqref{eq:BS}
prove both width assertions.

Now suppose $\ell(\lambda)\ge2b+1$. Then
$S_\lambda\ge L_b:=(4b^2-8b-5)/12$
by summing $\lfloor i/6\rfloor\ge(i-5)/6$ for $0\le i\le2b$.
Also $x\le1-4b/(6b-1)<1/3$, hence $\mu_S\ge m_b:=b(b-1)$.
For $b\ge350$, $L_b-M_b=(b^2-245b+55)/12\ge35b/4$ and $m_b-L_b\ge3b^2/5$, whose product is at
least $(21/4)b^3>5b^3$.
At the other endpoint, $U_b-M_b\ge b^2/8$ and
$m_b-U_b\ge b^2/4$. Their product is at least $b^4/32>5b^3$.
Theorem~\ref{thm:interval} applies again, and disjoint relaxed supports give the result directly.

Finally suppose $\ell(\lambda)\ge\lceil7b/4\rceil$.
The height estimate in Lemma~\ref{lem:shape} and
$\mu_T\le M_b\le b^2/4+20b$ give $L_\lambda-\mu_T\ge b^2/192-1037b/48\ge b^2/384$ for
$b\ge8296$. The source mean is at least $(b-1)(7b/4-1)/2$, so
$\mu_S-U_\lambda\ge3b^2/8-127b/8\ge3b^2/16$ for $b\ge85$.
If the supports overlap, both endpoint products are at least
$b^4/2048\ge5b^3$ for $b\ge10240$.
Corollary~\ref{prob:sixth-variance} and Theorem~\ref{thm:interval}
prove the last assertion; disjoint supports again give it directly.
\end{proof}

For $a=6$, Chebyshev's inequality and the exact means give an effective
form of Theorem~\ref{thm:bulk}.
\begin{corollary}[A uniform sixth-power interval]\label{cor:bulkfinite}
Let $0<\varepsilon\le1/2$, $b\ge1280\varepsilon^{-4}$, and
$\lambda\vdash6b$ satisfy $\lambda_1\le(1-\varepsilon)6b$.
Every integer $k$ with $\mu_T+\varepsilon^2b^2/8\le k\le\mu_T+\varepsilon^2b^2/4$
satisfies $[q^ks_\lambda]F_{6,b}\ge d_\lambda/2$.
\end{corollary}
\begin{proof}
The elementary estimate
$x\le(\lambda_1-1)/(N-1)$ implies $1-x\ge\varepsilon$.
From the exact means and $|r_6-x^6|\le20/b$,
$\mu_S-\mu_T\ge\frac34b(b-1)(1-x)^2-20b\ge\frac12\varepsilon^2b^2$
in the stated range. Here
$x^6-6x+5=(1-x)^2[3+(1+x)^2(x^2+2)]$.
Chebyshev's inequality in \eqref{eq:cdf}, with the variance bound
$8b^3$, gives a total error at most
$640/(\varepsilon^4b)\le1/2$, which proves the claim.
\end{proof}

\subsection{Hooks of growing depth}
Hook characters have the closed form below, so for hooks the exact variances of
Theorem~\ref{thm:exactvariance} can be evaluated and sharpen the constant in the order-$b$
margins of Corollary~\ref{cor:linear-margins}.
The exterior powers of the standard representation give the hook
characters:
\begin{equation}\label{eq:hookchar}
 \sum_{r=0}^{N-1}\chi^{(N-r,1^r)}(g)z^r
 =\frac{\prod_{C\in\Cyc(g)}(1-(-z)^{|C|})}{1+z}.
\end{equation}
\begin{theorem}[Hook intervals from exact variances]\label{thm:hookinterval}
Fix $a\ge2$, let $r_b/(ab)\to\rho\in(0,1)$, and set
$\lambda_b=(ab-r_b,1^{r_b})$. Write
\[
x=1-2\rho,\qquad z=\rho(1-\rho),\qquad
G=\frac{a(1-x)-1+x^a}{4}>0,
\]
\[
C_a(\rho)=\frac1{36}+\frac29(1-3z)^a
-\frac{x^{2a}}4-\frac{azx^{2a-2}}4.
\]

Then the exact conditional variances satisfy
\[
\frac{\operatorname{Var}T_{\lambda_b}}{b^3}\longrightarrow C_a(\rho),
\qquad
\frac{\operatorname{Var}S_{\lambda_b}}{b^3}\longrightarrow\frac{az}{12}.
\]

Consequently, for every constant
$c>\sqrt{C_a(\rho)az/12}/G$, the degree
$k_b=\lceil\mu_T(\lambda_b)+cb\rceil$
has $[q^{k_b}s_{\lambda_b}]F_{a,b}>0$ for all sufficiently large $b$.
The same conclusion holds for every integer degree between this lower
endpoint and $\lfloor\mu_S(\lambda_b)-cb\rfloor$. 

\end{theorem}
\begin{proof}
Put $M=ab-1$,
$\rho_M=r_b/M$, $x_M=1-2\rho_M$, and $z_M=\rho_M(1-\rho_M)$.
The hook character at $j$ disjoint transpositions is
\[
r(2^j)=\sum_{h=0}^j(-2)^h\binom jh
\frac{(r_b)_{\underline h}}{(M)_{\underline h}}
=x_M^j-\frac{2j(j-1)z_Mx_M^{j-2}}M+O(M^{-2})
\]
for fixed $j\ge2$; for $j=1$ it is exactly $x_M$.
The error is uniform when $\rho_M$ stays in a compact subinterval of
$(0,1)$. Expand the falling-factorial quotients to first order in $1/M$
and differentiate $(1-2\rho_M)^j$ twice.
The hook determinant formula also gives
$r(3^a)\to(1-3z)^a$, by selecting the finitely many nontrivial eigenvalues
of the $a$ three-cycles. The expansion of $r(2^j)$ at $j=a$ and $j=2a$
gives
\[
r(2^{2a})-r(2^a)^2
=-\frac{4a^2z_Mx_M^{2a-2}}M+O(M^{-2}).
\]

In the exact outer variance, use
$\beta_b-c_b^2/4=-b(b-1)(2b-3)/8$ and group the last two terms as
\[
V_L=v_b+\alpha_b r(3^a)
+(\beta_b-c_b^2/4)r(2^{2a})
+\frac{c_b^2}{4}\bigl(r(2^{2a})-r(2^a)^2\bigr).
\]

Dividing by $b^3$ gives $C_a(\rho)$. For the target, $V_K=O_a(b)$
by the formula for $V_K$ and
$r(2^2)-x_M^2=O(b^{-1})$. Cauchy--Schwarz gives
$C_{KL}=O_a(b^2)$, so these two terms do not affect the limit.

For the source, the formula for $V_K$ can be regrouped as
\[
V_K=av_b+a\alpha_b r(3)
+a(\beta_b-c_b^2/4)r(2^2)
+\frac{a^2c_b^2}{4}\bigl(r(2^2)-x_M^2\bigr).
\]

Here $r(3)\to1-3z$ and the last difference is exactly
$-4z_M/(M-1)$. The coefficient of $b^3$ is
\[
a\left(\frac1{36}+\frac29(1-3z)-\frac14x^2\right)-\frac{az}{4}
=\frac{az}{12}.
\]

The source outer operator has range $[0,c_a]$, hence bounded variance;
its covariance with the inner sum is $O_a(b^{3/2})$, proving the second
variance limit. Proposition~\ref{prop:means} gives
$(\mu_S-\mu_T)/b^2\to G$. At the stated two endpoints the lattice margin
product divided by $b^3$ tends to $cG$, whereas the exact standard-deviation
product divided by $b^3$ tends to $\sqrt{C_a(\rho)az/12}$. The strict
inequality in the hypothesis proves eventual coefficient positivity.

Concavity of the lattice margin product extends the endpoint estimates
to the full integer interval.
\end{proof}

\begin{corollary}\label{cor:growinghookinterval}
For all sufficiently large $b$, every integer $k$ satisfying
\[
 \left\lceil\mu_T+b/5\right\rceil\le k\le
 \left\lfloor\mu_S-b/5\right\rfloor
\]
has $[q^ks_{(5b,1^b)}]F_{6,b}>0$.
\end{corollary}
\begin{proof}
At $a=6$ and $\rho=1/6$, the constants in
Theorem~\ref{thm:hookinterval} are $C_6(1/6)=33733345/1088391168$, $a\rho(1-\rho)/12=5/72$, and
$G=793/2916$. The choice $c=1/5$ satisfies the strict hypothesis because
$1/25-C_6(1/6)(5/72)/G^2=1578804259/144886809600>0$.
\end{proof}

Exact variances can certify coefficients when the supports overlap.
\begin{example}\label{ex:exactmoment}
For $b=1200$, $\lambda=(6000,1^{1200})$, and $k=331423$,
\eqref{eq:hookchar} and Theorem~\ref{thm:exactvariance} give the rational
bounds
\[
 \mu_T<331217.24,\qquad \mu_S>719507.43,\qquad
 \sigma^2_{6,b}<53592619,\qquad \sigma^2_{b,6}<119979996.
\]
These bounds imply the strict inequality in \eqref{eq:exactcantelli};
hence $[q^{331423}s_{(6000,1^{1200})}]F_{6,1200}>0$.
The support overlap is $[119600,725400)$, so support separation alone
does not settle this coefficient.
\end{example}

\end{document}